\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[letterpaper,left=1in,bottom=1in,top=1in,right=1in]{geometry}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}

\usepackage{microtype}

\usepackage{setspace}
\usepackage[en-GB]{datetime2}
\DTMlangsetup[en-GB]{showdayofmonth=false}

\usepackage{titlesec}
\usepackage{titletoc}
\usepackage{enumitem}

\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,0,139}

\usepackage{amsmath}
\allowdisplaybreaks[4]
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{amsthm}

\newcommand{\newsiblingtheorem}[2]{%
  \newtheorem{#1}[theorem]{#2}%
  \AddToHook{env/#1/begin}{\crefalias{theorem}{#1}}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newsiblingtheorem{lemma}{Lemma}
\newsiblingtheorem{proposition}{Proposition}

\theoremstyle{definition}
\newsiblingtheorem{definition}{Definition}
\newsiblingtheorem{example}{Example}

\newcommand{\cX}{\mathcal{X}}
\newcommand{\cY}{\mathcal{Y}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\operatorname{\mathbb{E}}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\bx}{\mathbf{x}}
\newcommand{\bz}{\mathbf{z}}
\newcommand{\er}{\operatorname{er}}
\newcommand{\loo}{\operatorname{loo}}
\newcommand{\dev}{\operatorname{dev}}
\newcommand{\AG}{\mathrm{AG}}
\newcommand{\dN}{d_N}
\newcommand{\dDS}{d_{DS}}
\DeclarePairedDelimiter{\ceil}{\lceil}{\rceil}
\DeclarePairedDelimiter{\floor}{\lfloor}{\rfloor}

\usepackage[numbers]{natbib}
\usepackage{hyperref}
\hypersetup{
    colorlinks=true,
    linkcolor=linkblue,
    citecolor=linkblue,
    urlcolor=linkblue,
    linktocpage=true,
    breaklinks=true,
    pdftitle={Optimal Rates for Agnostic Multiclass Learning}
}
\usepackage[capitalize,noabbrev]{cleveref}
\crefname{example}{Example}{Examples}
\crefname{definition}{Definition}{Definitions}

\newenvironment{keywords}{\vspace{-\baselineskip} \leftskip\leftmargini \rightskip\leftmargini \noindent \ignorespaces \small {\bfseries Keywords:}}{\par}

\title{Optimal Rates for Agnostic Multiclass Learning}

\author{
    Steve Hanneke\thanks{Department of Computer Science, Purdue University, USA. Email: \texttt{steve.hanneke@gmail.com}} \and
    Shay Moran\thanks{Departments of Mathematics, Computer Science, and Data and Decision Sciences, Technion, and Google Research, Israel. Email: \texttt{smoran@technion.ac.il}} \and
    Amirreza Shaeiri\thanks{Department of Computer Science, Purdue University, USA. Email: \texttt{amirreza.shaeiri@gmail.com}} \and
    Tom Waknine\thanks{Department of Mathematics, Technion, Israel. Email: \texttt{tom.waknine@campus.technion.ac.il}}
}

\date{January 2027}

\begin{document}

\pagenumbering{roman}
\maketitle

\thispagestyle{empty}

\begin{abstract}
We determine the optimal sample complexity of agnostic multiclass PAC learning up to universal constant factors. For any hypothesis class with Natarajan dimension $\dN\ge1$ and finite Daniely--Shalev-Shwartz (DS) dimension $\dDS$, over a possibly infinite label space, we show that the number of examples needed to achieve excess error $\epsilon$ with probability at least $1-\delta$ is
\[
\Theta\bigg(\frac{\dN+\log(1/\delta)}{\epsilon^2}+\frac{\dDS}{\epsilon}\bigg)
\]
for all sufficiently small $\epsilon,\delta>0$. This removes the logarithmic factors from the bound that follows from the recent works of Cohen et al.\ (2026) and Pabbaraju (2026). When the best hypothesis in the class has error rate at most $\tau$, we improve the bound to
\[
O\bigg(\frac{\tau(\dN+\log(1/\delta))}{\epsilon^2}+\frac{\dDS+\log(1/\delta)}{\epsilon}\bigg),
\]
which is again optimal for $\dDS\ge2$ and interpolates between the realizable and the agnostic case. The second bound follows from the first one by a general reduction, in which an agnostic learner is trained to label many examples at once. Even in the binary case, this leads to a very large label space, and the reduction therefore relies on the fact that our first bound does not depend on the number of labels.\par\smallskip
\end{abstract}


\clearpage

\pagenumbering{arabic}

\setcounter{tocdepth}{2}
{\setlength{\parskip}{0.25em}
\tableofcontents}

\clearpage

\section{Introduction}\label{sec:intro}

Suppose that we want to recognize birds in photographs. There are more than ten thousand species of birds, but an experienced birdwatcher does not compare a photograph with all of them. Instead, a few candidates come to mind, and it remains to choose among them. These two steps can fail for very different reasons. A species that the birdwatcher has never seen before will not be among the candidates, even if it looks like no other bird. On the other hand, two similar species can be confused even after many encounters with both of them.

A similar situation arises in many learning problems in which the number of possible labels is very large. For instance, a language model must choose the next word of a text from an even larger vocabulary. In this work, we study how many examples are needed to avoid both kinds of mistakes, i.e., the \emph{sample complexity} of multiclass learning. We consider the agnostic PAC model \cite{Val84,Hau92,KSS94} with an input space $\cX$ and a (possibly infinite) label space $\cY$. Here, the learner is given i.i.d.\ examples from an unknown distribution over $\cX\times\cY$, and the goal is to output a classifier whose error rate is at most $\epsilon$ larger than that of the best hypothesis in a given class $\cH\subseteq\cY^{\cX}$.\footnote{Formally, this must hold with probability at least $1-\delta$ for a given $\delta\in(0,1)$. In order to simplify the discussion, we treat $\delta$ as a constant here and in \cref{sec:related}, except for the formal statements in \cref{sec:results}. We also assume suitable measurability conditions throughout (see \cref{sec:learning}).} The special case where the best hypothesis has error rate zero is called the \emph{realizable} case.

For two labels, the sample complexity is well understood. The \emph{fundamental theorem of PAC learning} asserts that a binary class is learnable if and only if its VC dimension $d$ is finite \cite{VC71,BEHW89}. Moreover, for $d\ge2$, the optimal sample complexity is $\Theta(d/\epsilon)$ in the realizable case \cite{Han16} and $\Theta(d/\epsilon^2)$ in the agnostic case \cite{VC74,Tal94}. It is therefore natural to ask for an analogue of the VC dimension in the multiclass setting.

Such an analogue was proposed by Natarajan \cite{Nat89} in the late 1980s. The \emph{Natarajan dimension} $\dN$ of $\cH$ is the largest integer $d$ for which there exist points $x_1,\dots,x_d\in\cX$ and two different labels for each of them such that all $2^d$ combinations of these labels are realized by hypotheses in $\cH$. In the binary case, this is just the VC dimension. As long as the number of labels is bounded, the Natarajan dimension indeed characterizes learnability \cite{Nat89,BCHL95}, but it remained open whether the same is true for infinite label spaces.

More than thirty years later, this question was answered in the negative by Brukhim et al.\ \cite{BCDMY22}, who constructed a class with Natarajan dimension one that is not learnable. They also proved that learnability is characterized by a different quantity, the \emph{DS dimension} $\dDS$ of Daniely and Shalev-Shwartz \cite{DS14}, in which the $2^d$ combinations are replaced by a more general set of labelings. Formally, $\dDS$ is the largest integer $d$ for which there exist points $x_1,\dots,x_d$ and a nonempty finite set of labelings of these points by hypotheses in $\cH$ with the following property: for any labeling in the set and any point $x_i$, the set contains another labeling that differs from it only at $x_i$. In the binary case, such a set must contain all $2^d$ labelings, and thus the two dimensions coincide. In general, however, $\dDS$ can be much larger than $\dN$, and it seemed that the Natarajan dimension had lost its role.

But this was not the end of the story. Recently, Cohen et al.\ \cite{CEHKMMZ26} showed that the Natarajan dimension returns in the agnostic case, where the sample complexity is governed by \emph{both} dimensions. Together with the work of Pabbaraju \cite{Pab26} on the realizable case, their results imply that, up to logarithmic factors in the upper bound, the agnostic sample complexity is of order
\begin{equation}\label{eq:rate}
\frac{\dN}{\epsilon^2}+\frac{\dDS}{\epsilon}.
\end{equation}

These terms correspond to the two steps of the birdwatcher, in reverse order. As in \cite{BCDMY22,CEHKMMZ26}, the learner first computes a short list of labels for every point. Suppose that with probability $p$, the best hypothesis is correct but its label is missing from the list. Then, about $1/p$ examples suffice to see such a case, and we can use it to improve the lists. It turns out that about $\dDS$ such improvements reduce $p$ by a constant factor. Therefore, most of the examples are needed at the end, when $p$ is close to $\epsilon$, and the first step requires about $\dDS/\epsilon$ examples in total. In the second step, the learner chooses a label from each list. To do so, it may have to decide, at each of $\dN$ points, which of two labels is slightly more likely than the other. This is similar to estimating the biases of $\dN$ coins and requires about $\dN/\epsilon^2$ examples.

However, there are two opposing conditions on the lists. On one hand, they should be long, so that only a few correct labels are missed. On the other hand, they should be short, since it seems harder to choose from a longer list. Indeed, the standard upper bound for $k$ labels is of order $\dN\log k/\epsilon^2$ \cite{DSBS15}, which suggests that we have to ``pay'' for the length of the lists with a logarithmic factor.

In the binary case, a similar factor of $\log(1/\epsilon)$ can be removed by the well-known technique of \emph{chaining} \cite{Tal94}, where the class is approximated at many different scales and we only have to control the differences between consecutive approximations. However, chaining proves more than what is needed for learning, namely \emph{uniform convergence}: the error rates of all hypotheses in the class can be estimated simultaneously from one sample. In the multiclass setting, this can be harder than learning. In fact, an example of Daniely et al.\ \cite{DSBS15} shows that uniform convergence can require $\Omega(\dN\log k/\epsilon^2)$ samples for $k$ labels, and it can even fail for learnable classes if the number of labels is infinite \cite{Nat89,DSBS15}. This raises the following question:
\begin{center}
\emph{Does a multiclass learner have to pay for the length of its lists,\\*
or is \eqref{eq:rate} the optimal rate?}
\end{center}

We show that \eqref{eq:rate} is the optimal rate for \emph{every} learnable class with $\dN\ge1$, without any logarithmic factors. Our main idea is to apply chaining to predictions from lists rather than to the class itself. To this end, we compute lists of many different lengths for every point. The longer lists are more accurate, but the short ones already give a rough approximation of any fixed hypothesis $h$, i.e., a prediction that is correct on most examples where $h$ is correct. We then use the longer lists to refine this prediction step by step. Intuitively, if the current prediction is already accurate, then only a few examples should be affected by the next change. The effect of such a small change is easy to estimate, even if there are many changes to choose from.

Unfortunately, the changes are not always small. Even an accurate list for a point $x$ need not contain $h(x)$ if this is not the correct label. Thus, two good approximations $f$ and $f'$ of $h$ may disagree whenever $h$ is incorrect. This does not matter as long as both of them are incorrect as well, because then their losses are the same. But suppose that there is a large set of examples on which exactly one of $f$ and $f'$ is correct. Since $f$ and $f'$ are correct on almost all examples where $h$ is correct, $h$ must be incorrect on most of this set. On these examples, either $f$ or $f'$ corrects a mistake of $h$. Therefore, at least one of the two predictions must be much better than $h$ itself.

This suggests a simple solution: we limit how much the loss may change in each step. If the next approximation is too far from the current prediction, then we go only \emph{part} of the way, i.e., we randomize between the two. The point is that when one of the two predictions is much better than $h$, we can afford to give up part of this improvement. In this way, we can follow the approximations of $h$ from the shortest to the longest lists and end up with a prediction that is almost as good as $h$. Of course, the learner does not know which hypothesis is the best one, so it has to consider all sequences of approximations. But since all of the changes are now small, we can use chaining to show that uniform convergence holds for the resulting predictions, even if it fails for the class itself. Therefore, the learner can choose among them by \emph{empirical risk minimization} (ERM), i.e., it simply takes a prediction with the smallest empirical error rate.

So far, we have not taken into account how good the best hypothesis is. The first term $\dN/\epsilon^2$ in \eqref{eq:rate} is caused by the examples on which even the best hypothesis is incorrect. In the realizable case, there are no such examples, and the optimal sample complexity is only $\Theta(\dDS/\epsilon)$ for $\dDS\ge2$ \cite{HMZ24,Pab26}. But what happens in between, when the best hypothesis has a small error rate $\tau>0$? In the binary case, the first term is then multiplied by $\tau$ \cite{DL95,MQZ26}. Our second main result is a \emph{first-order bound} of this form in the multiclass setting: for every class with $\dDS\ge2$, we show that the optimal rate is
\[
\frac{\tau\dN}{\epsilon^2}+\frac{\dDS}{\epsilon}.
\]

Perhaps surprisingly, the upper bound follows from our first result by a general reduction that uses the agnostic learner only as a black box. To see the idea, let us return to the birdwatcher and suppose that they misidentify one bird in a hundred. On one hundred random photographs, we then expect one mistake, but with probability $(0.99)^{100}>\frac13$, there is none at all. In the same way, a hypothesis with a small error rate $\tau>0$ is correct on an entire group of $\ceil{1/\tau}$ i.i.d.\ examples with constant probability. Thus, by treating each group as a single example, we are back in the regime of a constant error rate, where the agnostic bound \eqref{eq:rate} suffices.

Suppose for the moment that the learner also labels the examples in a group separately, using the same classifier for each of them. Then, an excess error of $\epsilon\le\tau$ on single examples corresponds to an excess error of order $b\epsilon$ on groups of $b=\ceil{1/\tau}$ examples. As we will show, passing to groups preserves $\dN$ and at most doubles $\dDS$. Thus, by \eqref{eq:rate}, we need about $\dN/(b\epsilon)^2+\dDS/(b\epsilon)$ groups of $b$ examples each, i.e., about $\tau\dN/\epsilon^2+\dDS/\epsilon$ examples in total.

In general, however, the learner may use the entire group to predict each of its labels, and the mistakes within a group may be arbitrarily correlated. To return from groups to single examples, we consider a new point together with many additional examples whose labels we already know. The main step of the reduction is to show that if a classifier labels a random group of $b$ of these examples correctly with probability $p$, then a single missing label can be predicted correctly from all the others with probability about $p^{1/b}$, just as if the examples in a group were labeled separately.

Finally, note that the label of a group is an entire sequence of labels. Thus, even in the binary case, there are $2^b$ possible labels for a group of $b$ examples. If we used the standard upper bound of order $\dN\log k/\epsilon^2$ for $k$ labels, then we would lose a factor of order $b$, i.e., the entire improvement. This is where we need a bound that does \emph{not} depend on the number of labels.

\subsection{Results}\label{sec:results}

We now state our results formally (all definitions can be found in \cref{sec:prelim}). Let $\cH$ be a class of hypotheses $h:\cX\to\cY$. More generally, a hypothesis may be undefined at some of the points, which always counts as a mistake. Given $n$ i.i.d.\ examples from an unknown distribution $P$ over $\cZ:=\cX\times\cY$, our algorithms output a classifier $\hat g:\cX\to\cY$ with error rate $\er_P(\hat g):=\Pr_{(x,y)\sim P}[\hat g(x)\ne y]$. The algorithms may use randomness, but the classifier itself is deterministic.

Instead of the error rate of the best hypothesis under $P$, we use the benchmark $\er_P(\cH)$ of Alon et al.\ \cite{AHHM21}, which measures how well the hypotheses in $\cH$ can fit a large sample from $P$. It is defined as the limit of $\E[\min_{h\in\cH}\er_{\bz}(h)]$ as $n\to\infty$, where $\er_{\bz}(h)$ denotes the error rate of $h$ on a sample $\bz$ of $n$ i.i.d.\ examples from $P$. Note that $\er_P(\cH)\le\inf_{h\in\cH}\er_P(h)$, where the inequality can be strict (see \cref{sec:example}). Therefore, the upper bounds below also hold relative to the best hypothesis under $P$. Throughout the paper, $C$ denotes a universal constant whose value may change from line to line.

Our first main result is the following upper bound for the agnostic setting.

\begin{theorem}[Agnostic bound]\label{thm:agnostic}
Let $\cH$ be a hypothesis class with Natarajan dimension $\dN$ and finite DS dimension $\dDS$. There exists an algorithm that, given $n\in\N$ i.i.d.\ examples from any distribution $P$ over $\cZ$, outputs a deterministic classifier $\hat g$ such that for any $\delta\in(0,1)$, with probability at least $1-\delta$,
\[
\er_P(\hat g)\le\er_P(\cH)+C\bigg(\sqrt{\frac{\dN+\log(1/\delta)}n}+\frac{\dDS}n\bigg).
\]
\end{theorem}

\begin{samepage}
If $\er_P(\cH)$ is small, then the first term can be improved as follows.

\begin{theorem}[First-order bound]\label{thm:first-order}
Let $\cH$ be a hypothesis class with Natarajan dimension $\dN$ and finite DS dimension $\dDS$. There exists an algorithm that, given $n\in\N$ i.i.d.\ examples from any distribution $P$ over $\cZ$, outputs a deterministic classifier $\hat g$ such that for any $\delta\in(0,1)$, with probability at least $1-\delta$,
\[
\er_P(\hat g)\le\tau+C\bigg(\sqrt{\frac{\tau(\dN+\log(1/\delta))}n}+\frac{\dDS+\log(1/\delta)}n\bigg),\qquad\text{where }\tau:=\er_P(\cH).
\]
Moreover, any learner with the guarantee of \cref{thm:agnostic} for the classes obtained by grouping examples (see \cref{sec:groups}) can be turned into such an algorithm by training it at most $1+\log_2n$ times.
\end{theorem}
\end{samepage}

For $\tau=0$, we recover the upper bound of \cite{Pab26} for the realizable case, and for constant $\tau>0$, we recover \cref{thm:agnostic}. Note that neither of the two algorithms needs to know $\delta$, and that the second one does not need to know $\tau$ either. The last part of \cref{thm:first-order} is the reduction described above. It uses the given learner as a black box, i.e., after training, we only query the resulting classifiers for their predictions. In this case, the constant $C$ in the bound depends only on the constant $C_0$ in the guarantee of the given learner. If $\tau$, $\delta$, $\dDS$, and $C_0$ are known, then it even suffices to train the learner once. Here, we only count the training runs and make no claims about the running time.

For $\dDS\ge1$, the following lower bound shows that both theorems are optimal up to constant factors, except for \cref{thm:first-order} in certain cases with $\dDS=1$.

\begin{theorem}[Lower bound]\label{thm:lower}
There exists a universal constant $c>0$ such that the following holds. Let $\cH$ be a hypothesis class with Natarajan dimension $\dN$ and finite DS dimension $\dDS\ge1$, let $n\in\N$, let $0<\delta\le\frac1{32}$, and let $\tau\in[0,1]$. If $\dDS=1$ and $\tau<\frac12$, assume in addition that $\cH$ contains two hypotheses that agree at one point and differ at another (and are defined at both points). Then, for any learner, there exists a distribution $P$ over $\cZ$ with $\er_P(\cH)\le\tau$ such that, given $n$ i.i.d.\ examples from $P$, with probability greater than $\delta$ its output $\hat g$ satisfies
\[
\er_P(\hat g)\ge\er_P(\cH)+c\min\bigg\{1,\ \sqrt{\frac{\tau(\dN+\log(1/\delta))}n}+\frac{\dDS+\log(1/\delta)}n\bigg\}.
\]
Moreover, if $0\le\tau\le\frac14$, then $P$ can be chosen so that $\er_P(\cH)=\tau$.
\end{theorem}

If $\dDS\ge2$, then there always exist two hypotheses that agree at one point and differ at another. For $\dDS=1$, this is still true for many natural classes, such as thresholds, but the assumption cannot be dropped, as the following example shows. Suppose that $\cH$ consists of two constant hypotheses and that $\er_P(\cH)\le\tau<\frac12$. Then, one of the two labels has probability at least $1-\tau>\frac12$. As soon as $n$ is large enough in terms of $\tau$ and $\delta$, a simple majority vote finds this label with probability at least $1-\delta$, and then the excess error is zero.

Finally, let us express the three theorems in terms of the sample complexity. Let $\cM^{\AG}_{\cH}(\epsilon,\delta)$ denote the number of examples that an optimal learner needs to achieve $\er_P(\hat g)\le\er_P(\cH)+\epsilon$ with probability at least $1-\delta$ under every distribution $P$. By \cref{thm:agnostic} and \cref{thm:lower} (with $\tau=1$), any hypothesis class with $\dN\ge1$ and $\dDS<\infty$ satisfies\footnote{If $\dN=0$, then all hypotheses agree wherever they are defined, and there is nothing to learn.}
\[
\cM^{\AG}_{\cH}(\epsilon,\delta)=\Theta\bigg(\frac{\dN+\log(1/\delta)}{\epsilon^2}+\frac{\dDS}\epsilon\bigg)
\]
for all $\epsilon$ and $\delta$ that are smaller than a universal constant. Similarly, if we only consider distributions with $\er_P(\cH)\le\tau$, then the optimal sample complexity of any class as in \cref{thm:lower} is
\[
\Theta\bigg(\frac{\tau(\dN+\log(1/\delta))}{\epsilon^2}+\frac{\dDS+\log(1/\delta)}\epsilon\bigg).
\]
For $\tau\le\frac14$, the same is true if we only consider distributions with $\er_P(\cH)=\tau$. Moreover, all of these statements remain valid if we replace $\er_P(\cH)$ by the more common benchmark $\inf_{h\in\cH}\er_P(h)$. Indeed, this only makes the upper bounds weaker, and it does not affect the lower bounds, because the two benchmarks coincide for the finitely supported distributions used in their proof (see \cref{sec:example}).

\subsection{Organization}\label{sec:organization}

After discussing related work in \cref{sec:related}, we give the definitions and an example illustrating the benchmark $\er_P(\cH)$ in \cref{sec:prelim}. In \cref{sec:agnostic}, we first solve a finite prediction problem in which the test points are known in advance and then deduce \cref{thm:agnostic}. In \cref{sec:first-order}, we prove \cref{thm:first-order,thm:lower}. The main step of the reduction is a combinatorial result about predicting a single missing label (\cref{sec:erasures}).

\section{Related Work}\label{sec:related}

The two-step structure of our first algorithm is due to Brukhim et al.\ \cite{BCDMY22}, who used it in the realizable case. They first reduced the label space to a short list for every point, which allowed them to prove that roughly $\dDS^{3/2}/\epsilon$ samples are sufficient. Since then, list learning has also been studied in its own right (see, e.g., \cite{CP23}). The optimal dependence on $\dDS$ was only recently established by Pabbaraju \cite{Pab26}, who proved a conjecture of Daniely and Shalev-Shwartz \cite{DS14} on the density of the \emph{one-inclusion graphs} of Haussler, Littlestone, and Warmuth \cite{HLW94}. A key ingredient of the proof is a lemma of Hanneke et al.\ \cite{HMMS26}, which asserts that every real-valued function on a finite class $\cH\subseteq\cY^{\cX}$ is a linear combination of functions that each depend only on the labels of at most $\dDS$ points. We will use this lemma twice: to learn our lists, and to show that the DS dimension at most doubles when we label many examples at once.

Classes with finite DS dimension are also learnable in the agnostic case \cite{DMY16}, where roughly $\dDS^{3/2}/\epsilon^2$ samples are sufficient \cite{BCDMY22}. However, much less was known about the optimal sample complexity. For $k$ labels, Daniely et al.\ \cite{DSBS15} proved a lower bound of $\Omega(\dN/\epsilon^2)$ for any learner and an upper bound of $O(\dN\log k/\epsilon^2)$ for ERM over the class. Of course, this upper bound is only meaningful for finite label spaces, and Daniely and Shalev-Shwartz \cite{DS14} explicitly asked for an optimal agnostic algorithm for general classes. The algorithm of Cohen et al.\ \cite{CEHKMMZ26} nearly achieves this goal, but it loses several logarithmic factors in both terms of \eqref{eq:rate}, even if we combine it with the optimal bound of \cite{Pab26} for the realizable case.

As discussed above, the main difficulty in removing these factors is that two good approximations of a hypothesis can be far from each other. It is worth pointing out that this difficulty also arises in the binary case if the hypotheses are allowed to be undefined at some of the points, where an approximation may then predict anything. For such \emph{partial} classes, agnostic learning was studied by Long \cite{Lon01} and, more systematically, by Alon et al.\ \cite{AHHM21}. The latter proved an upper bound of order $d\log^2(d/\epsilon)/\epsilon^2$ for classes of VC dimension $d$ and asked whether the logarithmic factor is necessary. As they pointed out, uniform convergence can fail for partial classes, and therefore the usual chaining argument is not available.

Partial classes also appear in our own proof, even if $\cH$ is total, i.e., if its hypotheses are defined everywhere. Indeed, if we compare two labels from a list, then a hypothesis may predict neither of them, which leads to a partial class with two labels. By a result of Alon et al.\ \cite{AHMW26}, such a class can be approximated by a small set of total functions, and in this way, we obtain a finite set of predictions for lists of any given length. As described in the introduction, we then move from each of these sets to the next one in steps of limited length, an idea that also appears in \cite{AHMW26}, and we choose the final prediction by ERM. Since we never use that the hypotheses in $\cH$ are defined everywhere, \cref{thm:agnostic} also holds for partial classes. In particular, it gives the optimal bound for partial classes with two labels, which shows that the logarithmic factor in the bound of \cite{AHHM21} is not necessary. For more than two labels, it improves the bound of Xu et al.\ \cite{XZGL26}, which is of order $\dDS^{3/2}/\epsilon^2$ up to logarithmic factors.

Let us now turn to first-order bounds, which are also known as \emph{optimistic rates}. In the PAC model, they have so far mostly been studied for total classes with two labels. The classical lower bound constructions in this setting go back to Devroye and Lugosi \cite{DL95}, but a matching upper bound was only found recently. Hanneke, Larsen, and Zhivotovskiy \cite{HLZ24} first showed that ERM (and in fact any \emph{proper} learner) can be suboptimal by a factor of $\sqrt{\log(1/\tau)}$ in the excess error. They also gave an improper learner that avoids this factor in the leading term, but still loses logarithmic factors in the lower-order term. For small $\tau$, this was improved by Asilis, H{\o}gsgaard, and Velegkas \cite{AHV25}, and the optimal bound for all values of $\tau$ is due to Mathiasen, Qian, and Zhivotovskiy \cite{MQZ26}.

While these algorithms are specifically designed for first-order bounds, our reduction can be applied to \emph{any} learner with the guarantee of \cref{thm:agnostic}. The improvement comes from training this learner for a different class, in which one hypothesis labels an entire group of examples. For total classes, this construction was also studied by Li \cite[Theorem~6.1]{Li26}, who showed that in the realizable case, $O(\dDS/\epsilon)$ groups are sufficient, no matter how large they are. It is important here that all examples in the group are labeled by the same hypothesis. If every example had its own hypothesis, then we would instead obtain the \emph{direct sums} of Hanneke, Moran, and Waknine \cite{HMW24}, whose dimensions can grow linearly with the size of the group.

\section{Definitions and Preliminaries}\label{sec:prelim}

\paragraph{Notation.}
We write $\N:=\{1,2,\dots\}$ and $[n]:=\{1,\dots,n\}$ for $n\in\N$. Let $\cX$ and $\cY$ denote the input space and the label space, both of which may be infinite, and define $\cZ:=\cX\times\cY$. The set of all finite sequences of examples is denoted by $\cZ^*:=\bigcup_{n\ge0}\cZ^n$. Finally, $\log$ denotes the natural logarithm.

\subsection{Agnostic Multiclass Learning}\label{sec:learning}

A \textbf{hypothesis} is a function $h:\cX\to\cY\cup\{\star\}$, where $\star\notin\cY$ and $h(x)=\star$ means that $h$ is undefined at $x$. A \textbf{hypothesis class} $\cH$ is a nonempty set of hypotheses. We say that $\cH$ is \textbf{total} if none of its hypotheses takes the value $\star$ and \textbf{partial} otherwise. Partial classes are a natural way of expressing assumptions on the data, such as margin conditions (see \cite{AHHM21} for a detailed discussion). However, this distinction plays no role in our proofs. The reader may also think of $\cH$ as a total class, but we will still need partial binary classes in \cref{sec:covers}.

Our learners are \emph{improper}, which means that their output need not belong to the class. In addition, we allow their predictions to be randomized. The final output of our algorithms is deterministic, but we use randomized predictions as an intermediate step, and our lower bound applies to them as well. Formally, a \textbf{randomized classifier} $g$ assigns to every $x\in\cX$ a probability distribution $g(\cdot\mid x)$ on $\cY$, and we write $g(y\mid x)$ for the probability of the label $y$. A (deterministic) classifier $g:\cX\to\cY$ is the special case in which each distribution $g(\cdot\mid x)$ is concentrated on a single label. For any example $z=(x,y)\in\cZ$, we define the losses
\[
\ell(h,z):=\ind\{h(x)\ne y\}\qquad\text{and}\qquad \ell(g,z):=1-g(y\mid x)
\]
of a hypothesis $h$ and of a randomized classifier $g$. Thus, the value $\star$ always counts as a mistake, while $\ell(g,z)$ is the probability that a label drawn from $g(\cdot\mid x)$ differs from $y$. For any distribution $P$ over $\cZ$, the error rate of a hypothesis or a randomized classifier $f$ under $P$ is defined as $\er_P(f):=\E_{z\sim P}[\ell(f,z)]$. Given a sequence $\bz=(z_1,\dots,z_n)\in\cZ^n$, the empirical error rate of $f$ on $\bz$ is defined as $\er_{\bz}(f):=\frac1n\sum_{i=1}^n\ell(f,z_i)$.

A \textbf{learner} $\cA$ is a (possibly randomized) algorithm which, given a sequence $\bz\in\cZ^*$ and a hypothesis class $\cH$, outputs a randomized classifier $\cA(\bz,\cH)$. Note that the error rate of $\cA(\bz,\cH)$ already averages over the randomness of its predictions. Therefore, the probability in our bounds is only over the sample and the randomness used in training.

Following Alon et al.\ \cite{AHHM21}, we compare the error rate of the output with the benchmark
\begin{equation}\label{eq:benchmark}
\er_P(\cH):=\lim_{n\to\infty}\E_{\bz\sim P^n}\Big[\min_{h\in\cH}\er_{\bz}(h)\Big].
\end{equation}
The minimum is attained, since $n\,\er_{\bz}(h)$ is always an integer. To see that the limit exists, fix a sample of size $n+1$, let $h$ be a hypothesis with the smallest empirical error rate on it, and delete one example uniformly at random. In expectation, this does not change the empirical error rate of $h$, so the expectation in \eqref{eq:benchmark} is nondecreasing in $n$. It is also at most $\er_P(h)$ for any $h\in\cH$. Thus, we have
\begin{equation}\label{eq:monotone}
\E_{\bz\sim P^n}\Big[\min_{h\in\cH}\er_{\bz}(h)\Big]\le\er_P(\cH)\le\inf_{h\in\cH}\er_P(h)\qquad\text{for any }n\in\N.
\end{equation}
Moreover, since changing one example changes the minimum by at most $1/n$, McDiarmid's inequality implies that the minimum converges to $\er_P(\cH)$ in probability as $n\to\infty$.

\begin{definition}[Multiclass agnostic PAC learning]\label{def:agnostic}
Let $\cH$ be a hypothesis class. The \textbf{agnostic (PAC) sample complexity} $\cM^{\AG}_{\cA,\cH}(\epsilon,\delta)$ of a learner $\cA$ is the smallest positive integer $n_0$ such that for any $n\ge n_0$ and any distribution $P$ over $\cZ$,
\[
\Pr_{\bz\sim P^n,\,\cA}\big[\er_P(\cA(\bz,\cH))-\er_P(\cH)>\epsilon\big]\le\delta,
\]
and it is infinite if no such integer exists. The agnostic (PAC) sample complexity of $\cH$ is defined as $\cM^{\AG}_{\cH}(\epsilon,\delta):=\inf_{\cA}\cM^{\AG}_{\cA,\cH}(\epsilon,\delta)$ for any $(\epsilon,\delta)\in(0,1)^2$.
\end{definition}

We say that a sequence $((x_1,y_1),\dots,(x_n,y_n))$ is \textbf{realizable} by $\cH$ if there exists $h\in\cH$ such that $h(x_i)=y_i$ for all $i\in[n]$. We say that $P$ is \textbf{realizable} if for every $n\in\N$, a sample from $P^n$ is realizable almost surely. By \eqref{eq:benchmark} and \eqref{eq:monotone}, this is equivalent to $\er_P(\cH)=0$. If we only consider such distributions (or any other family of distributions), then the sample complexity is defined in the same way. In the agnostic case, the error rate of the learner is usually compared with $\inf_{h\in\cH}\er_P(h)$ rather than $\er_P(\cH)$ (see \cref{sec:example} for the relation between these benchmarks).

\paragraph{Measurability.}
As usual, we need some mild conditions which guarantee that all events under consideration are measurable. We assume that $\cX$ and $\cY$ are nonempty standard Borel spaces, that all hypotheses are measurable, and that for every $n\in\N$, the set of all realizable sequences in $\cZ^n$ is measurable. By testing every subsequence of a sample, we see that the minimum in \eqref{eq:benchmark} is then measurable as well. The label predicted by a learner must be measurable jointly in the sample, the test point, and all random choices. For our upper bounds, we also assume that the function $\cR$ in \cref{lem:loo} can be chosen to be measurable, both for $\cH$ and, in the case of \cref{thm:first-order}, for the classes obtained by grouping examples. As we show after \cref{lem:loo}, this is always possible if $\cY$ is countable. In particular, if both $\cX$ and $\cY$ are countable, then there are no restrictions on $\cH$.

\subsection{Dimensions of Hypothesis Classes}\label{sec:dimensions}

We now define the combinatorial dimensions that appear in our bounds. For any sequence $\bx=(x_1,\dots,x_k)\in\cX^k$, let $\cH|_{\bx}:=\{(h(x_1),\dots,h(x_k)):h\in\cH\}\cap\cY^k$ denote the projection of $\cH$ to $\bx$. Note that only hypotheses that are defined at each of the points $x_1,\dots,x_k$ contribute to it.

\begin{definition}[Natarajan dimension, \cite{Nat89}]\label{def:natarajan}
We say that $\bx\in\cX^k$ is \textbf{N-shattered} by $\cH$ if there exist labels $a_1\ne b_1,\dots,a_k\ne b_k$ such that $\cH|_{\bx}\supseteq\{a_1,b_1\}\times\dots\times\{a_k,b_k\}$. The \textbf{Natarajan dimension} $\dN(\cH)$ of $\cH$ is the maximum size of an N-shattered sequence.
\end{definition}

The DS dimension replaces the product by a more general structure. We refer to the elements of $\cY^k$ as words. For a word $w\in\cY^k$ and $i\in[k]$, let $w_{-i}$ denote the word obtained from $w$ by deleting its $i$-th letter, and for $F\subseteq\cY^k$ let $F_{-i}:=\{w_{-i}:w\in F\}$. Two words $v,w\in\cY^k$ are \textbf{$i$-neighbors} if they differ exactly in the $i$-th letter (i.e., $v_{-i}=w_{-i}$ and $v_i\ne w_i$).

\begin{definition}[Pseudo-cube, \cite{BCDMY22}]\label{def:pseudocube}
A set $V\subseteq\cY^k$ is called a \textbf{pseudo-cube} of dimension $k$ if it is nonempty and finite, and if for every $v\in V$ and $i\in[k]$, there exists an $i$-neighbor of $v$ in $V$.
\end{definition}

\begin{definition}[DS dimension, \cite{DS14}]\label{def:ds}
We say that $\bx\in\cX^k$ is \textbf{DS-shattered} by $\cH$ if $\cH|_{\bx}$ contains a pseudo-cube of dimension $k$. The \textbf{DS dimension} $\dDS(\cH)$ of $\cH$ is the maximum size of a DS-shattered sequence.
\end{definition}

A dimension is infinite if there exist shattered sequences of arbitrarily large size, and it is zero if no nonempty sequence is shattered. The product in \cref{def:natarajan} is a pseudo-cube, which implies that $\dN(\cH)\le\dDS(\cH)$. Moreover, if $\dDS(\cH)>0$, then two hypotheses predict different labels at some point, and hence $\dN(\cH)>0$ as well. In the binary case, the only pseudo-cube of dimension $k$ is $\{0,1\}^k$, and thus both dimensions coincide with the VC dimension. For a partial class, this means that all $2^k$ labelings must be realized by hypotheses that are defined at each of the shattered points. We simply write $\dN$ and $\dDS$ if the class is clear from the context. Finally, note that a set $W\subseteq\cY^k$ can be viewed as a total class with domain $[k]$; we use the same notation for its dimensions.

\subsection{An Example: Learning Noisy Bits}\label{sec:example}

In this section, we use an example to compare $\er_P(\cH)$ with the usual benchmark $\inf_{h\in\cH}\er_P(h)$. The proofs of our upper bounds do not depend on this comparison. If $P$ has countable support, then $\er_P(\cH)=\inf_{h\in\cH}\er_P(h)$. Indeed, we can choose a finite part of the support whose probability is arbitrarily close to one. On this part, the hypotheses in $\cH$ have only finitely many different loss functions, so that uniform convergence holds. The remaining examples have a small probability and make up only a small fraction of a large sample, so they have little effect on the error rates. In general, however, there can be a large gap. This was already pointed out by Alon et al.\ \cite{AHHM21} for partial classes, and the following variant of their example shows that it also happens for total classes of small dimension.

\begin{example}[Learning noisy bits]\label{ex:bits}
Let $d\in\N$ and suppose that we want to learn $d$ unknown bits $\theta_1,\dots,\theta_d\in\{0,1\}$ from noisy observations. Each example consists of a uniformly random index $i\in[d]$ and a label $y$ that is equal to $\theta_i$ with probability $1-\eta$ and to $1-\theta_i$ with probability $\eta<\frac12$. In addition, the example contains a number $u$ that is drawn uniformly from $[0,1]$, independently of everything else. Thus, $\cX=[d]\times[0,1]$. We denote the distribution of the example $((i,u),y)$ by $P$.

We define a total class $\cH$ as follows. For any $v\in\{0,1\}^d$ and any finite set $A\subseteq[0,1]$, let $c_{v,A}\notin\{0,1\}$ be a label unique to the pair $(v,A)$, and let
\[
h_{v,A}(i,u):=\begin{cases}v_i&\text{if }u\in A,\\ c_{v,A}&\text{if }u\notin A.\end{cases}
\]
Let $\cH$ consist of all such $h_{v,A}$ and let $\cY$ consist of the two bits and all the labels $c_{v,A}$. Since finite sets have measure zero, every hypothesis in $\cH$ is incorrect almost surely, and hence $\inf_{h\in\cH}\er_P(h)=1$. However, given a finite sample, we can choose $A$ to contain all observed values of $u$. Then, the hypothesis $h_{v,A}$ predicts the bit $v_i$ on any example of the sample with index $i$. Therefore, the smallest empirical error rate is attained when $v$ consists of the majority votes of the observed copies of each bit. Using the law of large numbers, we get $\er_P(\cH)=\eta$. This is the error rate of the classifier $(i,u)\mapsto\theta_i$, which is the best possible classifier but does not belong to $\cH$. In particular, for $\eta=0$, almost every sample from $P$ is realizable, although every hypothesis in $\cH$ has error rate one.

Both dimensions of $\cH$ are equal to $d$. Indeed, by taking $A=\{0\}$, we get that the projection of $\cH$ to the points $(1,0),\dots,(d,0)$ contains $\{0,1\}^d$, so $\dN\ge d$. To see that $\dDS\le d$, let $V\subseteq\cH|_{\bx}$ be a pseudo-cube of dimension $k\ge2$. The label $c_{v,A}$ is used by only one hypothesis and thus appears in at most one word in $V$. It follows that a word $w\in V$ with $w_j=c_{v,A}$ has no $i$-neighbor in $V$ for $i\ne j$. We conclude that $V$ uses only the labels $0$ and $1$ and therefore $V=\{0,1\}^k$. Since no hypothesis predicts different bits at two points with the same index, the points in $\bx$ have different indices. Therefore, $k\le d$, as required.
\end{example}

For the above class and distribution, the usual benchmark is equal to one and hence useless. On the other hand, \cref{thm:agnostic} provides a learner whose error rate exceeds $\eta$ by at most $C\big(\sqrt{(d+\log(1/\delta))/n}+d/n\big)$ with probability at least $1-\delta$.\footnote{The measurability conditions from \cref{sec:learning} are satisfied, although the label space is uncountable. Indeed, we can encode $c_{v,A}$ by $v$ and the increasing sequence of the elements of $A$. If a sample contains a label $c_{v,A}$, then it is realizable if and only if $h_{v,A}$ is correct on all of its examples. Otherwise, it is realizable if and only if examples with the same index have the same label. For the function $\cR$ in \cref{lem:loo}, we can predict according to $h_{v,A}$ if some label $c_{v,A}$ occurs in the sample, and otherwise the bit that was observed for the given index. If there is no such bit or if the sample is not realizable, we predict zero. For any realizable sequence, this leads to at most $d$ mistakes, and the same rule also works for groups of examples.} Interestingly, the two benchmarks are nevertheless equivalent in the distribution-free setting: a learner that competes with the best hypothesis under every distribution with finite support also competes with $\er_P(\cH)$ under any distribution $P$, with exactly the same guarantee. In particular, the sample complexity in \cref{def:agnostic} does not depend on which benchmark is used.

\begin{lemma}\label{lem:benchmarks}
Let $\cH$ be a hypothesis class, let $n\in\N$ and $\epsilon,\delta\in(0,1)$, and let $\cA$ be a learner such that
\[
\Pr_{\bz\sim Q^n,\,\cA}\Big[\er_Q(\cA(\bz,\cH))>\inf_{h\in\cH}\er_Q(h)+\epsilon\Big]\le\delta
\]
for any distribution $Q$ over $\cZ$ with finite support. Then, for any distribution $P$ over $\cZ$,
\[
\Pr_{\bz\sim P^n,\,\cA}\big[\er_P(\cA(\bz,\cH))>\er_P(\cH)+\epsilon\big]\le\delta.
\]
\end{lemma}

\begin{proof}
Let $z_1,z_2,\dots$ be i.i.d.\ examples from $P$ and let $g$ be the output of $\cA$ on $(z_1,\dots,z_n)$. For any $M\ge n$, let $P_M$ denote the uniform distribution on the sequence $z_1,\dots,z_M$ and let $\tau_M:=\min_{h\in\cH}\er_{P_M}(h)$. Choose $i_1,\dots,i_n\in[M]$ independently and uniformly at random and run $\cA$ on $(z_{i_1},\dots,z_{i_n})$ instead. Given $z_1,\dots,z_M$, these are $n$ i.i.d.\ examples from $P_M$. By assumption, the error rate of the output under $P_M$ therefore exceeds $\tau_M+\epsilon$ with probability at most $\delta$. Let $q_M$ be the probability that the indices $i_1,\dots,i_n$ are distinct. Conditioned on this event, the output and $P_M$ have the same joint distribution as $g$ and $P_M$ by exchangeability. Thus, $q_M\cdot\Pr[\er_{P_M}(g)>\tau_M+\epsilon]\le\delta$.

Now, let $M\to\infty$. Then, $q_M$ converges to one and $\tau_M$ converges to $\er_P(\cH)$ in probability. Moreover, $\er_{P_M}(g)$ converges to $\er_P(g)$ in probability by the law of large numbers, since $z_{n+1},z_{n+2},\dots$ are independent of $g$. It follows that for any $\eta>0$, we have
\[
\Pr\big[\er_P(g)>\er_P(\cH)+\epsilon+\eta\big]\le\liminf_{M\to\infty}\Pr\big[\er_{P_M}(g)>\tau_M+\epsilon\big]\le\delta,
\]
and the lemma follows by letting $\eta\to0$.
\end{proof}

\section{Proof of the Agnostic Bound}\label{sec:agnostic}

In this section, we prove \cref{thm:agnostic}. The case $\dN=0$ is easy: any two hypotheses in $\cH$ that are defined at a point $x$ agree at $x$, since otherwise the sequence $(x)$ would be N-shattered. Let $g$ be a classifier that predicts this common label whenever it exists. For instance, we can take $g(x):=\cR(\emptyset,x)$ for the function $\cR$ in \cref{lem:loo} below (note that $\dDS=0$ as well). Then, $\ell(g,z)\le\ell(h,z)$ for all $h\in\cH$ and $z\in\cZ$, which together with \eqref{eq:monotone} implies that
\[
\er_P(g)=\E_{\bz\sim P^n}[\er_{\bz}(g)]\le\E_{\bz\sim P^n}\Big[\min_{h\in\cH}\er_{\bz}(h)\Big]\le\er_P(\cH)
\]
for any distribution $P$ over $\cZ$. We therefore assume from now on that $1\le\dN\le\dDS<\infty$.

Most of the proof is devoted to the following finite version of the problem, in which the learner knows the test points in advance (this is also known as the \emph{transductive} setting). Let $m\in\N$ and fix an arbitrary sequence $\bz=(z_1,\dots,z_{3m})\in\cZ^{3m}$, where $z_j=(x_j,y_j)$. The set $[3m]$ is partitioned uniformly at random into three sets $I$, $S$, and $T$ of size $m$. The learner is given the partition, all points $x_1,\dots,x_{3m}$, and the labels $y_j$ with $j\in I\cup S$. Its goal is to predict the remaining labels $y_j$ with $j\in T$. Note that the examples are arbitrary and that the only randomness comes from the partition and from the learner itself. We refer to this problem as the \textbf{finite prediction problem}.

A \textbf{prediction} $g=(g_j)_{j\in S\cup T}$ consists of a probability distribution $g_j$ on $\cY$ for every $j\in S\cup T$, and its loss at $j$ is defined as $\ell_j(g):=1-g_j(y_j)$. We say that a prediction is \textbf{deterministic} if each $g_j$ is concentrated on a single label $f_j$, in which case we identify it with the word $f=(f_j)_{j\in S\cup T}\in\cY^{S\cup T}$. For a hypothesis $h\in\cH$, let $\ell_j(h):=\ell(h,z_j)$. If $f$ is a prediction or a hypothesis, we write $\er_S(f):=\frac1m\sum_{j\in S}\ell_j(f)$ and $\er_T(f):=\frac1m\sum_{j\in T}\ell_j(f)$.

\begin{proposition}\label{prop:finite}
There exists an algorithm for the finite prediction problem such that for any $m\in\N$ and any $\bz\in\cZ^{3m}$, its prediction $\hat g$ satisfies
\[
\E[\er_T(\hat g)]\le\min_{h\in\cH}\er_{\bz}(h)+C\bigg(\sqrt{\frac{\dN}m}+\frac{\dDS}m\bigg).
\]
\end{proposition}

As in \cite{BCDMY22,CEHKMMZ26}, our algorithm proceeds in two steps. In the first step, we use the labels on $I$ to construct a short list of labels for every $j\in S\cup T$ such that for any fixed $h\in\cH$, the lists contain almost all correct predictions of $h$ in expectation. In the second step, we use the labels on $S$ to choose a distribution over the labels in each list. The two steps correspond to the terms $\dDS/m$ and $\sqrt{\dN/m}$ in the above bound, respectively.

However, more accurate lists are also longer. If we used only the most accurate lists, then our bound on their length would lead to an additional logarithmic factor in the term $\sqrt{\dN/m}$. To avoid this, we use lists at \emph{all} scales (i.e., accuracies) $4^{-1},4^{-2},\dots,4^{-J}$, where
\[
J\text{ is the largest integer such that }4^J\le\frac m{32\dDS}.
\]
If $J\le0$, then $m<128\dDS$ and the bound in \cref{prop:finite} is trivial. We therefore assume that $J\ge1$ throughout the proof of the proposition. Moreover, the choice of $J$ implies that $4^{-J}<128\dDS/m$.

\subsection{Learning Short Lists}\label{sec:lists}

We begin by using the labels on $I$ to learn the lists. The key ingredient is a rule that predicts the label of each example in a realizable sequence from the other examples and makes at most $\dDS$ mistakes in total. The existence of such a rule was proved by Pabbaraju \cite{Pab26} in the language of one-inclusion graphs. We include a short version of the proof, which is based on two lemmas that we will need again in \cref{sec:first-order}. The first one is a simple consequence of Hall's theorem and concerns the following problem. Suppose that the $i$-th letter of an unknown word $w$ in a set $W\subseteq\cY^k$ is deleted, and that we want to recover it from the index $i$ and the remaining word $w_{-i}$. The lemma provides a function $\psi$ that is correct for many indices $i$, simultaneously for all words in $W$.

\begin{lemma}\label{lem:hall}
Let $W\subseteq\cY^k$ and let $r:W\to\{0,1,\dots,k\}$ be a function such that any finite set $F\subseteq W$ satisfies $\sum_{w\in F}r(w)\le\sum_{i=1}^k|F_{-i}|$. Then, there exists a function $\psi:[k]\times\cY^{k-1}\to\cY$ such that for any $w\in W$, we have $\psi(i,w_{-i})=w_i$ for at least $r(w)$ indices $i\in[k]$.
\end{lemma}

\begin{proof}
Consider the bipartite graph whose left side contains $r(w)$ copies of each word $w\in W$ and whose right side is $[k]\times\cY^{k-1}$, where each copy of $w$ is adjacent to the $k$ vertices $(i,w_{-i})$ with $i\in[k]$. Given a finite set of vertices on the left side, let $F$ be the set of all words with at least one copy in it. Then, this set of vertices has at most $\sum_{w\in F}r(w)$ elements and exactly $\sum_{i=1}^k|F_{-i}|$ neighbors. Thus, Hall's condition holds. Since any vertex on the left side has only finitely many neighbors, Hall's theorem \cite{Hal48} provides a matching that covers the entire left side, even if $W$ is infinite. If $(i,u)$ is matched to a copy of $w$, we define $\psi(i,u):=w_i$; otherwise, we define $\psi(i,u)$ arbitrarily. The $r(w)$ copies of a word $w\in W$ are matched to vertices $(i,w_{-i})$ with distinct indices $i$, each of which satisfies $\psi(i,w_{-i})=w_i$.
\end{proof}

We will apply \cref{lem:hall} to the projections of $\cH$. In order to verify its assumption, we use the following lemma of Hanneke et al.\ \cite{HMMS26} (see also \cite[Section~4]{Li26} for a similar proof). For a word $w\in\cY^k$ and a set $A\subseteq[k]$, let $w|_A\in\cY^A$ denote the restriction of $w$ to the coordinates in $A$.

\begin{lemma}[{\cite[proof of Theorem~2.1]{HMMS26}}]\label{lem:span}
Let $F\subseteq\cY^k$ be a finite set of DS dimension at most $d$. Then, the functions $w\mapsto\ind\{w|_A=a\}$ with $A\subseteq[k]$, $|A|\le d$, and $a\in\cY^A$ span the space $\R^F$ of all real functions on $F$.
\end{lemma}

\begin{proof}
Suppose not. Then, there exists a nonzero function $c\in\R^F$ that is orthogonal to all of these functions. For $A\subseteq[k]$ and $a\in\cY^A$, let $c_A(a)$ be the sum of $c(w)$ over all $w\in F$ with $w|_A=a$. We choose a set $A$ of minimum size such that $c_A$ is not identically zero. Such a set exists (note that $c_{[k]}=c$ on $F$) and satisfies $|A|>d$ by the choice of $c$.

We claim that the (finite and nonempty) set $V:=\{a\in\cY^A:c_A(a)\ne0\}$ is a pseudo-cube. Indeed, let $a\in V$ and $i\in A$. By the minimality of $A$, the function $c_{A\setminus\{i\}}$ is identically zero. Therefore, the sum of $c_A(b)$ over all $b\in\cY^A$ that agree with $a$ on $A\setminus\{i\}$ is zero. As $c_A(a)\ne0$, there must be some $b\ne a$ in this sum with $c_A(b)\ne0$, which is an $i$-neighbor of $a$ in $V$. Thus, $V$ is a pseudo-cube of dimension $|A|>d$ whose elements are restrictions of words in $F$. This contradicts the assumption on the DS dimension of $F$.
\end{proof}

We are now ready to construct the prediction rule. For a sequence $\bz\in\cZ^k$ and $i\in[k]$, let $\bz_{-i}$ denote the sequence obtained from $\bz$ by deleting its $i$-th example.

\begin{lemma}[{\cite[Section~5.1 and Lemma~A.1]{Pab26}}]\label{lem:loo}
There exists a function $\cR:\cZ^*\times\cX\to\cY$ such that for any $k\in\N$ and any realizable sequence $\bz=((x_1,y_1),\dots,(x_k,y_k))$, we have $\cR(\bz_{-i},x_i)\ne y_i$ for at most $\dDS$ indices $i\in[k]$. Moreover, $\cR(\bz,x)$ does not depend on the order of the examples in $\bz$.
\end{lemma}

\begin{proof}
For any $k\in\N$ and any set $X\subseteq\cX$ of size $k$, fix an ordering of its elements and let $W\subseteq\cY^k$ be the projection of $\cH$ to the resulting sequence. We first show that any finite set $F\subseteq W$ satisfies
\begin{equation}\label{eq:density}
\sum_{i=1}^k|F_{-i}|\ge(k-\dDS)\,|F|.
\end{equation}
Since the DS dimension of $F$ is at most $\dDS$, it follows from \cref{lem:span} that the space $\R^F$ has a basis that consists of functions $w\mapsto\ind\{w|_A=a\}$ with $|A|\le\dDS$. For any $i\in[k]$, the basis functions with $i\notin A$ are linearly independent and depend only on $w_{-i}$, so there are at most $|F_{-i}|$ of them. On the other hand, each of the $|F|$ basis functions satisfies $i\notin A$ for at least $k-\dDS$ indices $i$. This proves \eqref{eq:density}. Therefore, we can apply \cref{lem:hall} to $W$ with $r(w):=\max\{k-\dDS,0\}$, and we denote the resulting function by $\psi_X$.

Let us now define $\cR(\bz,x)$. If some point occurs in $\bz$ with two different labels, let $\cR(\bz,x)$ be a fixed label. Otherwise, if $x$ occurs in $\bz$, let $\cR(\bz,x)$ be the label of $x$ in $\bz$. In the remaining case, let $X$ be the set that consists of $x$ and all points in $\bz$. We then define $\cR(\bz,x):=\psi_X(i,u)$, where $i$ is the position of $x$ in the ordering of $X$ and $u$ is the word formed by the labels of the other elements of $X$.

Clearly, $\cR(\bz,x)$ does not depend on the order of the examples in $\bz$. Now, let $\bz$ be a realizable sequence as in the lemma and let $X$ be the set of its points. If $x_i$ occurs more than once in $\bz$, then $\cR(\bz_{-i},x_i)=y_i$. The remaining indices $i$ correspond to different elements of $X$. The labels of the elements of $X$ form a word in $W$. Therefore, the choice of $\psi_X$ implies that $\cR(\bz_{-i},x_i)\ne y_i$ for at most $\dDS$ of them, as required.
\end{proof}

If $\cY$ is countable, then we can choose $\cR$ to be measurable. To see this, we order the points of $X$ by a fixed Borel order, enumerate the words in $\cY^k$, and construct the matching in the proof of \cref{lem:hall} step by step: we go through the copies of the words in $W$ in order and match each of them to its first unused neighbor for which Hall's condition still holds for the remaining vertices. Such a neighbor exists because the remaining graph always has a matching that covers the left side. At the unmatched vertices, we use a fixed label. Each step depends only on countably many events of the form $F\subseteq W$ with $F$ finite, which are measurable by assumption. For uncountable $\cY$, we let $\cR$ be a measurable function as assumed in \cref{sec:learning}. (Here and below, we use fixed Borel orders to break ties in finite sets.)

We will use \cref{lem:loo} via the following standard leave-one-out argument. Let $z_1,\dots,z_k$ be exchangeable random examples such that the sequence $\bz=(z_1,\dots,z_k)$ is realizable almost surely. By symmetry, the probability that $\cR(\bz_{-i},x_i)\ne y_i$ is the same for all $i\in[k]$. Thus, \cref{lem:loo} implies that
\begin{equation}\label{eq:exchangeable}
\Pr\big[\cR((z_1,\dots,z_{k-1}),x_k)\ne y_k\big]\le\frac{\dDS}k.
\end{equation}

Let us now turn to the construction of the lists, for which we use a multiplicative weights algorithm, as in \cite{CEHKMMZ26}. The basic idea is to read the labels on $I$ in a random order and to maintain weights on a set of experts, each of which applies $\cR$ to a small number of examples. Since we do not know on which examples a given hypothesis is correct, there is an expert for every possible set of training examples \cite{BDPSS09,HMRST23}. This expert ``sleeps'' until all of these examples have been read \cite{Blu97,FSSW97}. At any time, a label belongs to the list for a point if the experts that predict this label have at least a certain fraction of the total weight. Following the idea of \cite[Algorithm~3]{CEHKMMZ26}, we reward an expert only if it predicts a correct label that is missing from our list. We will run this algorithm several times, and the following lemma describes a single run, which we call a phase.

\begin{lemma}\label{lem:phase}
Let $k:=16\dDS$, let $R\subseteq[3m]$, and let $q\ge4$ be an integer such that $kq\le|R|$. Assume that the labels of $kq$ uniformly random distinct elements of $R$ are revealed one after another in a uniformly random order. Then, there is an algorithm that constructs a list $L_j\subseteq\cY$ of size at most $q^2$ for every remaining $j\in R$ (i.e., for every $j\in R$ whose label has not been revealed) such that the following holds. For any $h\in\cH$ and any set $A\subseteq\{j\in R:h(x_j)=y_j\}$, the expected number of remaining $j\in A$ with $y_j\notin L_j$ is at most
\[
\frac{4|R|}q+\frac{|A|}{16}.
\]
\end{lemma}

\begin{proof}
One label is revealed in each of the rounds $1,\dots,kq$. For each set $B\subseteq[kq]$ of $k$ rounds, we introduce an expert with initial weight one. This expert sleeps until all rounds in $B$ are over. From then on, it is awake and predicts the label $\cR(\bz_B,x_j)$ for every $j\in R$, where $\bz_B$ consists of the $k$ examples that were revealed in the rounds in $B$.

At the beginning of each round, the algorithm forms a list for every remaining $j\in R$. A label $y\in\cY$ belongs to this list if the experts that are awake and predict $y$ for $j$ have at least a $q^{-2}$ fraction of the total weight of all experts. In particular, the list contains at most $q^2$ labels. Then, the next label is revealed. If it is missing from its list, the algorithm multiplies the weight of every expert that is awake and predicted this label by $q$; otherwise, the weights remain unchanged. In the end, the algorithm outputs the lists from the beginning of a uniformly random round (which is chosen in advance).

We first show that the weight of any expert is multiplied at most $3k$ times. If a label is missing from its list, then the experts that predicted it have less than a $q^{-2}$ fraction of the total weight. Therefore, the total weight grows by a factor of at most $1+(q-1)q^{-2}\le e^{1/q}$ in every round, so that at the end of the phase it is at most
\[
\binom{kq}k\,e^k\le(eq)^k\,e^k\le q^{3k}.
\]
On the other hand, if the weight of an expert is multiplied $a$ times, then its final weight is $q^a$. Thus, $a\le3k$.

Now, let $h$ and $A$ be as in the lemma. We call a round a \emph{hit} if it reveals the label of an element of $A$, and we call a hit an \emph{omission} if this label is missing from its list. We claim that the expected number of omissions is at most
\begin{equation}\label{eq:omissions}
4k+\frac1{16}\cdot\frac{kq\,|A|}{|R|}.
\end{equation}

There are at most $k$ omissions among the first $k$ hits. If there are more than $k$ hits, consider the expert that corresponds to the set $B$ of the first $k$ hits. In every later omission, either its weight is multiplied by $q$ (which happens at most $3k$ times) or it makes a mistake. To bound the number of mistakes, note that conditioned on which rounds are hits, the elements of $A$ that are revealed in these rounds are uniformly random and distinct. Thus, the $k$ examples that correspond to $B$ together with the example of any fixed later hit are exchangeable. They are also realizable, since $h$ is correct on $A$. By \eqref{eq:exchangeable}, it follows that the expert makes a mistake on this later hit with probability at most $\dDS/(k+1)<\frac1{16}$. Since the expected number of hits is $kq\,|A|/|R|$, this proves \eqref{eq:omissions}.

It remains to relate the omissions to the lists. At the beginning of a given round, let $N$ be the number of remaining $j\in A$ whose label is missing from its list. The next label that is revealed belongs to a uniformly random remaining element of $R$. Thus, the round is an omission with probability at least $N/|R|$. It follows from \eqref{eq:omissions} that for a uniformly random round, the expectation of $N$ is at most
\[
\frac{|R|}{kq}\bigg(4k+\frac1{16}\cdot\frac{kq\,|A|}{|R|}\bigg)=\frac{4|R|}q+\frac{|A|}{16}.
\]
This completes the proof, since any $j\in R$ that remains at the end of the phase also remains at the beginning of this round.
\end{proof}

By running one phase for every scale, we now obtain all of the lists. We can allow the term $|A|/16$ in \cref{lem:phase} because a label that is missed in one phase can still be found in the next one.

\begin{lemma}\label{lem:lists}
There is an algorithm that, given the points $x_1,\dots,x_{3m}$, the set $I$, and the labels $y_j$ with $j\in I$, constructs lists $L^i_j\subseteq\cY$ with $1\le|L^i_j|\le2\cdot16^i$ for all $i\in[J]$ and $j\in S\cup T$, such that any $h\in\cH$ satisfies
\[
\E\big|\{j\in S\cup T:h(x_j)=y_j\notin L^i_j\}\big|\le16\cdot4^{-i}m\qquad\text{for all }i\in[J].
\]
\end{lemma}

\begin{proof}
The algorithm reads the labels on $I$ in a uniformly random order and in $J$ phases. In phase $i$, it applies \cref{lem:phase} with $q=4^i$ to the set $R$ of all $j\in[3m]$ whose label has not been read in the previous phases. By the choice of $J$, the total number of labels that are read is at most
\[
\sum_{i=1}^J16\dDS\cdot4^i\le\frac43\cdot16\dDS\cdot4^J\le\frac23m.
\]
In particular, $I$ is large enough and $R$ always contains $S\cup T$. Recall that $I$ is a uniformly random subset of $[3m]$ and that its elements are read in a uniformly random order. Therefore, given everything that happened in the previous phases, the labels that are read in phase $i$ belong to uniformly random distinct elements of $R$, as required in \cref{lem:phase}. Now, for each $j\in S\cup T$, let $L^i_j$ consist of a fixed label and of all labels in the lists that were constructed for $j$ in the phases $1,\dots,i$. Then, $1\le|L_j^i|\le1+16+\dots+16^i\le2\cdot16^i$.

Let $h\in\cH$ and $A_0:=\{j\in[3m]:h(x_j)=y_j\}$. For $i\in[J]$, let $A_i$ be the set of all $j\in A_{i-1}$ whose label $y_j$ has not been read at the end of phase $i$ and is missing from the list constructed in phase $i$. Applying \cref{lem:phase} to the set $A=A_{i-1}$ (conditioned on the previous phases), we get
\[
\E|A_i|\le\frac{4\cdot3m}{4^i}+\frac{\E|A_{i-1}|}{16}.
\]
Since $|A_0|\le3m$, it follows by induction that $\E|A_i|\le12\cdot4^{-i}m+4\cdot4^{-i}m=16\cdot4^{-i}m$. The lemma follows, since any $j\in S\cup T$ with $h(x_j)=y_j\notin L_j^i$ belongs to $A_i$.
\end{proof}

\subsection{From Lists to Finite Sets of Predictions}\label{sec:covers}

Next, we use the lists to approximate the hypotheses in $\cH$ by finite sets of predictions. In order to choose a label from a list, we compare the labels in pairs. Each comparison is a binary problem, but a hypothesis may predict neither of the two labels, so the corresponding class is partial. The following lemma of Alon et al.\ \cite{AHMW26} shows that such a class can be approximated by a small set of total functions. We include a short proof for completeness.

\begin{lemma}[Approximate disambiguation, {\cite[Theorem~2.4]{AHMW26}}]\label{lem:disambiguation}
Let $d\in\N$, let $E$ be a finite set, let $W\subseteq\{-1,1,\star\}^E$ be a class of VC dimension at most $d$, and let $0<\alpha\le\frac12$. Then, there exists a finite nonempty set $\cU\subseteq\{-1,1\}^E$ with $\log|\cU|\le Cd\log^2(1/\alpha)$ such that for any $w\in W$, there exists $u\in\cU$ with
\[
\big|\{e\in E:w(e)\ne\star\text{ and }u(e)\ne w(e)\}\big|\le\alpha|E|.
\]
\end{lemma}

\begin{proof}
If $E$ or $W$ is empty, any singleton $\cU$ suffices. We may thus assume that both are nonempty. As in boosting, we first find finitely many functions such that for any $w\in W$ and any distribution that is not too concentrated, one of them approximates $w$ better than a random guess. We then take majority votes.

For two functions $u,v:E\to\R$, let $\langle u,v\rangle:=\frac1{|E|}\sum_{e\in E}u(e)v(e)$ and $\|v\|:=\langle v,v\rangle^{1/2}$. For $w\in W$, let $\cP_w$ be the set of all probability distributions $p$ on $E$ that assign probability zero to the points at which $w$ is undefined and probability at most $\frac2{\alpha|E|}$ to any other point. For $p\in\cP_w$, define $v_{w,p}:E\to\R$ by $v_{w,p}(e):=|E|\,p(e)\,w(e)$ if $w(e)\ne\star$ and $v_{w,p}(e):=0$ otherwise. Then, $\|v_{w,p}\|\le\frac2\alpha$. Moreover, any $u\in\{-1,1\}^E$ satisfies
\begin{equation}\label{eq:margin}
\langle u,v_{w,p}\rangle=\sum_{e:w(e)\ne\star}p(e)\,u(e)\,w(e)=1-2\Pr_{e\sim p}[u(e)\ne w(e)].
\end{equation}

\emph{A random function.} Consider the function $\cR$ provided by \cref{lem:loo} for the class $W$, with the labels $-1$ and $1$. Let $k:=16d$, let $\bz$ be a sequence of $k$ i.i.d.\ uniformly random elements of $E\times\{-1,1\}$, and let $Q$ be the distribution of the random function $\cR(\bz,\cdot)$. We claim that for any $w\in W$ and $p\in\cP_w$,
\begin{equation}\label{eq:weak}
\Pr_{u\sim Q}\big[\langle u,v_{w,p}\rangle\ge\tfrac12\big]\ge\beta,\qquad\text{where }\beta:=\frac12\Big(\frac\alpha4\Big)^k.
\end{equation}
Indeed, suppose for the moment that $\bz$ consists of $k$ i.i.d.\ points from $p$ together with their labels under $w$. By \eqref{eq:exchangeable}, the function $\cR(\bz,\cdot)$ then disagrees with $w$ on a further point from $p$ with probability at most $d/(k+1)<\frac1{16}$. Markov's inequality implies that with probability at least $\frac12$, the sequence $\bz$ is such that $\Pr_{e\sim p}[\cR(\bz,e)\ne w(e)]\le\frac14$, in which case $\langle\cR(\bz,\cdot),v_{w,p}\rangle\ge\frac12$ by \eqref{eq:margin}. Finally, note that $p(e)\le\frac4\alpha\cdot\frac1{2|E|}$ for any $e\in E$. Therefore, any given sequence is at most $(4/\alpha)^k$ times more likely in this experiment than in the definition of $Q$, which implies \eqref{eq:weak}.

\emph{Finitely many functions.} Let $K:=\ceil{(32/(\alpha\beta))^2}$, let $u_1,\dots,u_K$ be i.i.d.\ samples from $Q$, and let $\phi(s):=\max\{s-\frac14,0\}$. Let $\sigma_1,\dots,\sigma_K$ be independent and uniformly random signs. Using symmetrization and the one-sided contraction principle \cite[(4.20)]{LT91} (note that $\phi$ is $1$-Lipschitz and $\phi(0)=0$), we get
\begin{align*}
\E\sup_{\|v\|\le2/\alpha}\bigg(\E_{u\sim Q}\big[\phi(\langle u,v\rangle)\big]-\frac1K\sum_{j=1}^K\phi(\langle u_j,v\rangle)\bigg)
&\le\frac2K\E\sup_{\|v\|\le2/\alpha}\sum_{j=1}^K\sigma_j\langle u_j,v\rangle\\*
&=\frac4{\alpha K}\E\bigg\|\sum_{j=1}^K\sigma_ju_j\bigg\|\le\frac4{\alpha\sqrt K}\le\frac\beta8.
\end{align*}
Fix $u_1,\dots,u_K$ such that the supremum on the left-hand side is at most $\beta/8$. For any $w\in W$ and $p\in\cP_w$, we have $\E_{u\sim Q}[\phi(\langle u,v_{w,p}\rangle)]\ge\frac\beta4$ by \eqref{eq:weak}. Thus, the average of $\phi(\langle u_j,v_{w,p}\rangle)$ over $j\in[K]$ is positive. In particular, there exists $j\in[K]$ with
\begin{equation}\label{eq:edge}
\langle u_j,v_{w,p}\rangle>\tfrac14.
\end{equation}

\emph{Majority votes.} Let $N:=\ceil{32\log(2/\alpha)}$, and let $\cU$ be the set of all majority votes of $N$ functions among $u_1,\dots,u_K$, where repetitions are allowed and ties are resolved in favor of $1$. Then,
\[
\log|\cU|\le N\log K\le C\log(1/\alpha)\log\frac1{\alpha\beta}\le Cd\log^2(1/\alpha).
\]

It remains to show that for any $w\in W$, some $u\in\cU$ has the desired property. This is clear if $w$ is defined on fewer than $\frac\alpha2|E|$ points. Otherwise, $\cP_w$ is a nonempty compact convex set. By \eqref{eq:edge} and the minimax theorem, there exists a probability distribution $\nu$ on $[K]$ such that $\E_{j\sim\nu}\langle u_j,v_{w,p}\rangle\ge\frac14$ for all $p\in\cP_w$. Let $E'$ be the set of all points $e$ at which $w$ is defined and $\E_{j\sim\nu}[u_j(e)w(e)]<\frac14$. If $|E'|\ge\frac\alpha2|E|$, then the uniform distribution on $E'$ belongs to $\cP_w$, which contradicts the choice of $\nu$. Thus, $|E'|<\frac\alpha2|E|$. At any other point where $w$ is defined, the majority vote of $N$ i.i.d.\ samples from $\nu$ disagrees with $w$ with probability at most $e^{-N/32}\le\frac\alpha2$ by Hoeffding's inequality. Thus, the expected number of disagreements is at most $\alpha|E|$, and the claim follows by the probabilistic method.
\end{proof}

Let us return to the finite prediction problem, where it suffices to approximate a hypothesis on the examples on which it is correct. For $h\in\cH$, a deterministic prediction $f\in\cY^{S\cup T}$, and a finite nonempty set $\cF\subseteq\cY^{S\cup T}$, let
\[
\er^h(f):=\frac1m\big|\{j\in S:h(x_j)=y_j\ne f_j\}\big|\qquad\text{and}\qquad\er^h(\cF):=\min_{f\in\cF}\er^h(f).
\]
Thus, $\er^h(f)$ is the fraction of the examples in $S$ on which $h$ is correct and $f$ is not.

\begin{lemma}\label{lem:covers}
There is an algorithm that, given the points $x_1,\dots,x_{3m}$, the set $I$, and the labels $y_j$ with $j\in I$, constructs finite nonempty sets $\cF_1,\dots,\cF_J\subseteq\cY^{S\cup T}$ such that the following holds for any $i\in[J]$.
\begin{enumerate}[label=(\alph*),topsep=0pt,itemsep=0pt]
\item $\log|\cF_i|\le C\dN i^2$.
\item $\E[\er^h(\cF_i)]\le C4^{-i}$ for any $h\in\cH$.
\item $\E\big[\sup_{h\in\cH}\er^h(\cF_i)\big]\le C2^{-i}$.
\end{enumerate}
\end{lemma}

It will be important that the construction does not depend on how $S\cup T$ is divided into $S$ and $T$. Also note that the bound in (c) is weaker than the one in (b), but it holds \emph{uniformly} over the class. We will need the stronger bound only for the last set $\cF_J$.

\begin{proof}
Let $i\in[J]$ and let $L^i_j$ be the lists from \cref{lem:lists}. For any $j\in S\cup T$ and any pair of distinct labels in $L^i_j$, we choose an order $(a,b)$ of the pair and call the triple $(j,a,b)$ a comparison. Since $|L_j^i|\le2\cdot16^i$, the set $E$ of all comparisons satisfies $|E|\le2m\cdot\frac12(2\cdot16^i)^2=4^{4i+1}m$. Each $h\in\cH$ defines a partial function $w_h\in\{-1,1,\star\}^E$ by
\[
w_h(j,a,b):=\begin{cases}1&\text{if }h(x_j)=a,\\-1&\text{if }h(x_j)=b,\\\star&\text{otherwise.}\end{cases}
\]
The VC dimension of the class $\{w_h:h\in\cH\}$ is at most $\dN$. Indeed, if the comparisons $(j_1,a_1,b_1),\dots,(j_k,a_k,b_k)$ are shattered by this class, then the projection of $\cH$ to $(x_{j_1},\dots,x_{j_k})$ contains $\{a_1,b_1\}\times\dots\times\{a_k,b_k\}$, which implies that $k\le\dN$. Therefore, \cref{lem:disambiguation} with $\alpha:=4^{-5i-1}$ yields a set $\cU\subseteq\{-1,1\}^E$ with $\log|\cU|\le C\dN i^2$ such that every $w_h$ disagrees with some $u\in\cU$ on at most $\alpha|E|\le4^{-i}m$ of the points at which $w_h$ is defined.\footnote{To choose $\cU$ in a measurable way, we apply \cref{lem:disambiguation} to the larger class that also contains all functions obtained from the functions $w_h$ by replacing some of the signs by $\star$. This does not change the VC dimension. Moreover, a function belongs to the larger class if and only if some hypothesis in $\cH$ predicts all the labels chosen by its signs, which is a measurable condition by assumption. Thus, we can find a smallest suitable set $\cU$ by a finite search.}

Any $u\in\cU$ chooses a winner in each comparison, namely $a$ if $u(j,a,b)=1$ and $b$ if $u(j,a,b)=-1$. Note that at most one label in $L^i_j$ wins all of its comparisons at $j$. We define $f^u_j$ to be this label if it exists and the first label in $L^i_j$ otherwise. This yields a prediction $f^u=(f^u_j)_{j\in S\cup T}$, and we set $\cF_i:=\{f^u:u\in\cU\}$. Item (a) then follows from the bound on $|\cU|$.

We now prove (b). Let $h\in\cH$ and choose $u\in\cU$ for $w_h$ as above. Consider any $j\in S$ with $h(x_j)=y_j\ne f^u_j$. If $y_j\in L^i_j$, then $y_j$ wins all of its comparisons at $j$ according to $w_h$, but not according to $u$. Thus, $u$ and $w_h$ disagree on some comparison at $j$. It follows that
\begin{equation}\label{eq:lost}
m\er^h(\cF_i)\le\big|\{j\in S:h(x_j)=y_j\notin L^i_j\}\big|+4^{-i}m.
\end{equation}
The right-hand side has expectation at most $17\cdot4^{-i}m$ by \cref{lem:lists}, and (b) follows.

It remains to prove (c). The idea is that no hypothesis is correct on many of the examples whose labels are likely to be missing from their lists. For $j\in[3m]$, let $p_j:=\Pr[j\in S\text{ and }y_j\notin L^i_j]$. For any $h\in\cH$, the sum of $p_j$ over all $j$ with $h(x_j)=y_j$ is at most $16\cdot4^{-i}m$ by \cref{lem:lists}, so that $p_j>2^{-i}$ for at most $16\cdot2^{-i}m$ of them. Together with \eqref{eq:lost}, this yields
\[
m\sup_{h\in\cH}\er^h(\cF_i)\le16\cdot2^{-i}m+\big|\{j\in S:y_j\notin L_j^i\text{ and }p_j\le2^{-i}\}\big|+4^{-i}m.
\]
The second term on the right-hand side does not depend on $h$, and its expectation is at most $3m\cdot2^{-i}$. Taking expectations therefore completes the proof.
\end{proof}

\subsection{Choosing a Prediction}\label{sec:choosing}

We now use the labels on $S$ to choose a prediction, which will complete the proof of \cref{prop:finite}. Recall from \cref{lem:covers} that the set $\cF_J$ contains a good approximation of any fixed hypothesis in $\cH$. A natural idea is therefore to apply ERM to $\cF_J$, i.e., to choose an element of $\cF_J$ that minimizes the error rate on $S$. However, a union bound over $\cF_J$ then leads to a term of order $\sqrt{\dN J^2/m}$, which is too large by a factor of $J$. Instead, we apply ERM to predictions that are constructed step by step: we start with an element of $\cF_1$ and then move towards elements of $\cF_2,\dots,\cF_J$, one after another. Although the later sets contain many more predictions, their contribution is small as long as the later steps are short.

As explained in the introduction, the difficulty is that two good approximations of a hypothesis $h$ may disagree whenever $h$ is incorrect. Therefore, a full step from one of them to the other can be long. This is why we limit the length of the steps, as was done in \cite[Lemma~4.2]{AHMW26} for approximations that are close to a common target. To find the right limit, we measure the distance between two predictions or hypotheses $g$ and $g'$ by
\[
\Delta(g,g'):=\bigg(\frac1m\sum_{j\in S}\big(\ell_j(g)-\ell_j(g')\big)^2\bigg)^{1/2}.
\]

How far can a good approximation of $h$ be from $h$ itself? To answer this question, let $h\in\cH$ and let $f$ be a deterministic prediction. For any $j\in S$, the difference $\ell_j(f)-\ell_j(h)\in\{-1,0,1\}$ is equal to $1$ if and only if $h$ is correct on the $j$-th example and $f$ is not. Adding its square gives twice the indicator of this event. Averaging over $S$, we get
\begin{equation}\label{eq:potential}
\er_S(f)-\er_S(h)+\Delta(f,h)^2=2\er^h(f).
\end{equation}
Thus, a good approximation $f$ of $h$ can only be far from $h$ if its error rate is much smaller than that of $h$, in which case it suffices to keep part of this improvement. On the other hand, if $f$ is not better than $h$, then $\Delta(f,h)\le\sqrt{2\er^h(f)}$. For a best approximation $f$ of $h$ in $\cF_i$, this is at most $\sqrt{2\rho_i}$, where
\[
\rho_i:=\sup_{h\in\cH}\er^h(\cF_i).
\]
This suggests using $\sqrt{2\rho_i}$ as the maximum length of the step from $\cF_i$ towards $\cF_{i+1}$. To compute $\rho_i$, the learner considers all realizable subsequences of the examples in $S$. On each of them, it minimizes the number of mistakes over $\cF_i$. The largest of these minima is $m\rho_i$.

We can now describe the learner. For any choice of $f_1\in\cF_1,\dots,f_J\in\cF_J$, it constructs a chain of predictions $g_1,\dots,g_J$ as follows. Let $g_1:=f_1$. For $i=2,\dots,J$, we randomize between $g_{i-1}$ and $f_i$ by setting
\begin{equation}\label{eq:chain}
g_i:=(1-\lambda_i)\,g_{i-1}+\lambda_if_i,
\end{equation}
where $\lambda_i$ is the largest number in $[0,1]$ such that $\lambda_i\,\Delta(g_{i-1},f_i)\le\sqrt{2\rho_{i-1}}$. Since the loss is affine in the prediction, the length of this step is indeed
\begin{equation}\label{eq:step}
\Delta(g_{i-1},g_i)=\lambda_i\,\Delta(g_{i-1},f_i)\le\sqrt{2\rho_{i-1}}.
\end{equation}
Let $\cG$ be the finite set of all endpoints $g_J$ of these chains. The learner applies ERM to this set, i.e., it outputs a prediction $\hat g\in\cG$ that minimizes $\er_S(\hat g)$.

We first show that $\cG$ contains a good prediction. To this end, we consider the chain for which every $f_i$ is a best approximation of a given hypothesis $h$. Although the chain need not reach $f_i$ in the $i$-th step, the following lemma shows that the left-hand side of \eqref{eq:potential} is no larger for $g_i$ than for $f_i$.

\begin{lemma}\label{lem:approximation}
Let $h\in\cH$ and for every $i\in[J]$, let $f_i\in\cF_i$ be such that $\er^h(f_i)=\er^h(\cF_i)$. Then, the corresponding chain $g_1,\dots,g_J$ satisfies
\[
\er_S(g_i)-\er_S(h)+\Delta(g_i,h)^2\le2\er^h(\cF_i)\qquad\text{for all }i\in[J].
\]
\end{lemma}

\begin{proof}
For a prediction $g$, let $\Phi(g):=\er_S(g)-\er_S(h)+\Delta(g,h)^2$. By \eqref{eq:potential}, we have $\Phi(f_i)=2\er^h(\cF_i)$ for all $i\in[J]$. Since $g_1=f_1$, this proves the claim for $i=1$. Now, let $i\ge2$, assume that the claim holds for $i-1$, and let $b:=\Delta(g_{i-1},f_i)$. By \eqref{eq:chain}, the loss of $g_i$ is a convex combination of the losses of $g_{i-1}$ and $f_i$. Expanding the square, we get
\[
\Delta(g_i,h)^2=(1-\lambda_i)\,\Delta(g_{i-1},h)^2+\lambda_i\,\Delta(f_i,h)^2-\lambda_i(1-\lambda_i)\,b^2
\]
and therefore
\[
\Phi(g_i)=(1-\lambda_i)\big(\Phi(g_{i-1})-\lambda_ib^2\big)+\lambda_i\,\Phi(f_i).
\]
If $\lambda_i=1$, then the claim follows immediately. Otherwise, the choice of $\lambda_i$ implies that $\lambda_ib=\sqrt{2\rho_{i-1}}$. By the induction hypothesis, we have
\[
\lambda_ib^2\ge\lambda_i^2b^2=2\rho_{i-1}\ge2\er^h(\cF_{i-1})\ge\Phi(g_{i-1}).
\]
Thus, $\Phi(g_i)\le\lambda_i\,\Phi(f_i)\le2\er^h(\cF_i)$.
\end{proof}

In particular, $\cG$ contains a prediction whose error rate on $S$ is at most $\er_S(h)+2\er^h(\cF_J)$. Note that the approximation errors of the sets $\cF_1,\dots,\cF_{J-1}$ do not appear in this bound.

It remains to compare the error rates on $S$ and $T$ for all predictions in $\cG$. We begin with a standard bound for a fixed set of vectors (see \cite[Lemma~9]{LRS15} and \cite[Lemma~4]{ZH18} for similar bounds). For $v\in\R^{S\cup T}$, let
\[
\dev(v):=\bigg|\frac1m\sum_{j\in T}v_j-\frac1m\sum_{j\in S}v_j\bigg|\qquad\text{and}\qquad\|v\|_S:=\frac1m\sum_{j\in S}|v_j|.
\]

\begin{lemma}\label{lem:split}
Let $U$ be a set of size $2m$, let $V\subseteq[-1,1]^U$ be finite and nonempty, and let $0<\gamma\le1$. If $U$ is partitioned uniformly at random into two sets $S$ and $T$ of size $m$, then
\[
\E\max_{v\in V}\big(\dev(v)-\gamma\|v\|_S\big)\le\frac{5\log(2|V|)}{\gamma m}.
\]
\end{lemma}

\begin{proof}
We generate the partition as follows. First, we divide $U$ into pairs $\{a_1,b_1\},\dots,\{a_m,b_m\}$ uniformly at random. Then, for each $j\in[m]$, an independent and uniformly random sign $\sigma_j$ determines which element of the pair belongs to $T$, namely $a_j$ if $\sigma_j=1$ and $b_j$ if $\sigma_j=-1$. The other element belongs to $S$. Let $v\in V$ and $s\in\{-1,1\}$. Then,
\[
s\bigg(\sum_{a\in T}v_a-\sum_{a\in S}v_a\bigg)-\gamma\sum_{a\in S}|v_a|=\sum_{j=1}^m\sigma_jc_j-\frac\gamma2\sum_{a\in U}|v_a|,
\]
where $c_j:=s(v_{a_j}-v_{b_j})+\frac\gamma2(|v_{a_j}|-|v_{b_j}|)$. Since $\gamma\le1$ and $|v_a|\le1$ for all $a\in U$, we have $c_j^2\le\frac92(v_{a_j}^2+v_{b_j}^2)\le5(|v_{a_j}|+|v_{b_j}|)$. We condition on the pairs and let $t:=\gamma/5$. Using the inequality $\frac12(e^x+e^{-x})\le e^{x^2/2}$, we get
\[
\E\exp\bigg(t\sum_{j=1}^m\sigma_jc_j-\frac{t\gamma}2\sum_{a\in U}|v_a|\bigg)\le\exp\bigg(\Big(\frac{5t^2}2-\frac{t\gamma}2\Big)\sum_{a\in U}|v_a|\bigg)=1.
\]
Summing over all $v\in V$ and $s\in\{-1,1\}$ and applying Jensen's inequality, we get
\[
tm\E\max_{v\in V}\big(\dev(v)-\gamma\|v\|_S\big)\le\log(2|V|),
\]
which proves the lemma.
\end{proof}

Note that \cref{lem:split} does not apply directly to the set $\cG$ because the coefficients in \eqref{eq:chain} depend on $S$. Instead, we apply it to the differences between the losses of predictions in the sets $\cF_i$ and show that this is sufficient for any coefficients that satisfy \eqref{eq:step}. This yields uniform convergence for the set $\cG$.

\begin{lemma}\label{lem:endpoints}
We have $\E\big[\max_{g\in\cG}|\er_T(g)-\er_S(g)|\big]\le C\sqrt{\dN/m}$.
\end{lemma}

\begin{proof}
We condition on $I$ and on the sets $\cF_1,\dots,\cF_J$. By construction, $(S,T)$ is still a uniformly random partition of $[3m]\setminus I$, and the losses of all elements of $\cF_1,\dots,\cF_J$ are determined (recall that $\bz$ is fixed). For a prediction $g$, let $\ell(g):=(\ell_j(g))_{j\in S\cup T}$, so that $|\er_T(g)-\er_S(g)|=\dev(\ell(g))$. Let $V_1:=\{\ell(f):f\in\cF_1\}$, and for $i=2,\dots,J$, let
\[
V_i:=\{0\}\cup\big\{\ell(f)-\ell(f'):f\in\cF_i\text{ and }f'\in\cF_1\cup\dots\cup\cF_{i-1}\big\}.
\]
For $i\in[J]$, let $\gamma_i:=2^{i/4}\sqrt{\dN/m}$ and $M_i:=\max_{v\in V_i}(\dev(v)-\gamma_i\|v\|_S)$. We have $\gamma_i\le1$ because $2^{i/2}\le4^J\le m/\dN$, and \cref{lem:covers}(a) implies that $\log(2|V_i|)\le C\dN i^2$. Thus, \cref{lem:split} gives
\begin{equation}\label{eq:maxima}
\E[M_i]\le\frac{C\dN i^2}{\gamma_im}=Ci^2\,2^{-i/4}\sqrt{\frac{\dN}m}.
\end{equation}

Now, consider an arbitrary chain $g_1,\dots,g_J$ and let $f_1,\dots,f_J$ be the corresponding elements of $\cF_1,\dots,\cF_J$. We claim that for $i=2,\dots,J$,
\begin{equation}\label{eq:increment}
\dev(\ell(g_i)-\ell(g_{i-1}))\le\gamma_i\sqrt{2\rho_{i-1}}+M_i.
\end{equation}
It follows from \eqref{eq:chain} that $g_{i-1}=\sum_{k<i}\mu_kf_k$ with nonnegative coefficients $\mu_k$ that sum to one. Setting $v_k:=\ell(f_i)-\ell(f_k)\in V_i$ for $k<i$, we get
\[
\ell(g_i)-\ell(g_{i-1})=\lambda_i\big(\ell(f_i)-\ell(g_{i-1})\big)=\lambda_i\sum_{k<i}\mu_kv_k.
\]
Since $f_i$ is deterministic, its loss at any given $j$ is either zero or one. In the first case, the $j$-th entries of all vectors $v_k$ are at most zero; in the second case, they are all at least zero. This means that there are \emph{no cancellations} in the sum, and hence $\|\ell(g_i)-\ell(g_{i-1})\|_S=\lambda_i\sum_{k<i}\mu_k\|v_k\|_S$. Together with the triangle inequality, this implies that
\[
\dev(\ell(g_i)-\ell(g_{i-1}))-\gamma_i\|\ell(g_i)-\ell(g_{i-1})\|_S\le\lambda_i\sum_{k<i}\mu_k\big(\dev(v_k)-\gamma_i\|v_k\|_S\big)\le M_i,
\]
where the last inequality uses that $M_i\ge0$, since $0\in V_i$. By the Cauchy--Schwarz inequality and \eqref{eq:step}, we have $\|\ell(g_i)-\ell(g_{i-1})\|_S\le\Delta(g_{i-1},g_i)\le\sqrt{2\rho_{i-1}}$, and \eqref{eq:increment} follows.

Since $\ell(g_1)\in V_1$ and $\|\ell(g_1)\|_S\le1$, we have $\dev(\ell(g_1))\le\gamma_1+M_1$. By \eqref{eq:increment} and the triangle inequality, we conclude that
\[
\max_{g\in\cG}|\er_T(g)-\er_S(g)|\le\gamma_1+M_1+\sum_{i=2}^J\big(\gamma_i\sqrt{2\rho_{i-1}}+M_i\big).
\]
We now take expectations over $I$ and $\cF_1,\dots,\cF_J$ as well. By Jensen's inequality and \cref{lem:covers}(c), we have $\E\sqrt{2\rho_{i-1}}\le C2^{-i/2}$, and hence $\gamma_i\E\sqrt{2\rho_{i-1}}\le C2^{-i/4}\sqrt{\dN/m}$. Together with \eqref{eq:maxima}, this shows that the expectation of the maximum is at most $C\sqrt{\dN/m}\,\sum_{i\ge1}i^2\,2^{-i/4}$. This series converges, and the lemma follows.
\end{proof}

\begin{proof}[Proof of \cref{prop:finite}]
Let $h\in\cH$ be a hypothesis that minimizes $\er_{\bz}(h)$, which does not depend on the partition. By the choice of $\hat g$ and \cref{lem:approximation}, we have $\er_S(\hat g)\le\er_S(h)+2\er^h(\cF_J)$. Since $S$ is a uniformly random subset of $[3m]$, we have $\E[\er_S(h)]=\er_{\bz}(h)$. Moreover, $\E[\er^h(\cF_J)]\le C4^{-J}\le C\dDS/m$ by \cref{lem:covers}(b). Together with \cref{lem:endpoints}, we get
\[
\E[\er_T(\hat g)]\le\E[\er_S(\hat g)]+C\sqrt{\frac{\dN}m}\le\er_{\bz}(h)+C\bigg(\sqrt{\frac{\dN}m}+\frac{\dDS}m\bigg),
\]
which proves the proposition.
\end{proof}

\subsection{From the Finite Problem to a Distribution}\label{sec:conversion}

It remains to convert the learner from \cref{prop:finite} into a learner for an arbitrary distribution. We do this for general learners because we will need the same argument again in \cref{sec:first-order}. We say that a learner $\cA$ is \textbf{symmetric} if its output is determined by the sample and does not depend on the order of the examples. The output may still be a randomized classifier. In particular, if the learner makes random choices, then we average its predictions over all of them. For a symmetric learner $\cA$ and a sequence $\bz=(z_1,\dots,z_k)\in\cZ^k$, we define the leave-one-out error rate
\[
\loo_{\cA}(\bz):=\frac1k\sum_{i=1}^k\ell(\cA(\bz_{-i}),z_i),
\]
where we omit the class $\cH$ from the notation.

The following lemma shows that a bound on the leave-one-out error rates implies a bound on the error rate that holds with high probability, provided that we average the outputs of the learner over many prefixes of the sample. This technique was introduced by Aden-Ali et al.\ \cite{AACSZ23} for the realizable case and was later extended to the agnostic case \cite{DKY25,MQZ26}.

\begin{lemma}\label{lem:conversion}
Let $\cA$ be a symmetric learner, let $n\in\N$, and let $K:=\{k\in\N:n/2<k\le n\}$. Given $n$ i.i.d.\ examples $z_1,\dots,z_n$ from a distribution $P$ over $\cZ$, let
\[
\bar g:=\frac1{|K|}\sum_{k\in K}\cA(z_1,\dots,z_{k-1}).
\]
Then, for any $0<\lambda\le1$ and $t>0$, with probability at least $1-e^{-t}$,
\[
\er_P(\bar g)\le\frac{1+2\lambda}{|K|}\sum_{k\in K}\loo_{\cA}(z_1,\dots,z_k)+\frac{8t}{\lambda n}.
\]
\end{lemma}

\begin{proof}
For $k\in K$, let $g_k:=\cA(z_1,\dots,z_{k-1})$ and $X_k:=\ell(g_k,z_k)$. We will compare the sum of the losses $X_k$ both with the sum of the error rates $\er_P(g_k)$ and with the sum of the leave-one-out error rates. For any random variable $X$ with values in $[0,1]$ and any $s\in\R$, we have $e^{sX}\le1+(e^s-1)X$ by convexity, and therefore
\begin{equation}\label{eq:mgf}
\E[e^{sX}]\le1+(e^s-1)\E[X]\le\exp\big((e^s-1)\E[X]\big).
\end{equation}
The same inequality holds for conditional expectations.

First, we reveal the examples in their original order. The classifier $g_k$ depends only on $z_1,\dots,z_{k-1}$. Therefore, the conditional expectation of $X_k$ given these examples is $\er_P(g_k)$. Applying \eqref{eq:mgf} with $s=-\lambda$ successively for the elements $k$ of $K$ (starting with the largest one), we obtain
\begin{equation}\label{eq:forward}
\E\exp\bigg((1-e^{-\lambda})\sum_{k\in K}\er_P(g_k)-\lambda\sum_{k\in K}X_k\bigg)\le1.
\end{equation}

Next, we reveal the examples in the opposite order. For $k\in K$, let $\cS_k$ be the $\sigma$-algebra generated by all measurable functions of $z_1,\dots,z_n$ that do not depend on the order of the first $k$ examples. By exchangeability, the first $k$ examples are in a uniformly random order given $\cS_k$. Since $\cA$ is symmetric, the conditional expectation of $X_k$ given $\cS_k$ is therefore $\loo_{\cA}(z_1,\dots,z_k)$. Moreover, $\loo_{\cA}(z_1,\dots,z_k)$ as well as $X_{k'}$ and $\loo_{\cA}(z_1,\dots,z_{k'})$ for all $k'>k$ are $\cS_k$-measurable. Applying \eqref{eq:mgf} with $s=\lambda$ successively for the elements $k$ of $K$ (now starting with the smallest one), we get
\begin{equation}\label{eq:backward}
\E\exp\bigg(\lambda\sum_{k\in K}X_k-(e^{\lambda}-1)\sum_{k\in K}\loo_{\cA}(z_1,\dots,z_k)\bigg)\le1.
\end{equation}

Combining \eqref{eq:forward} and \eqref{eq:backward} with the Cauchy--Schwarz inequality yields
\[
\E\exp\bigg(\frac{1-e^{-\lambda}}2\sum_{k\in K}\er_P(g_k)-\frac{e^{\lambda}-1}2\sum_{k\in K}\loo_{\cA}(z_1,\dots,z_k)\bigg)\le1.
\]
By Markov's inequality, with probability at least $1-e^{-t}$ the exponent is at most $t$, i.e.,
\[
\er_P(\bar g)=\frac1{|K|}\sum_{k\in K}\er_P(g_k)\le\frac{e^{\lambda}}{|K|}\sum_{k\in K}\loo_{\cA}(z_1,\dots,z_k)+\frac{2t}{(1-e^{-\lambda})|K|}.
\]
The lemma follows, since $e^{\lambda}\le1+2\lambda$, $1-e^{-\lambda}\ge\lambda/2$, and $|K|\ge n/2$.
\end{proof}

The average in \cref{lem:conversion} is a randomized classifier. We now show how to turn it into a deterministic one by using some additional examples. In \cref{sec:first-order}, it will be important that this requires fewer examples if the error rate is small. We use the interval construction of Pabbaraju \cite[Section~5.2.1]{Pab26}. As in the binary case \cite[Section~3.3]{MQZ26}, the mistakes can be split into two families of nested events, which allows us to avoid a logarithmic factor.

\begin{lemma}\label{lem:rounding}
Let $g$ be a randomized classifier and let $r:=\er_P(g)$. Suppose that for every $x\in\cX$, the distribution $g(\cdot\mid x)$ is supported on finitely many labels, which are given to us in a list together with their probabilities (as measurable functions of $x$). Given $g$ and $m\in\N$ i.i.d.\ examples from $P$, a learner can construct a deterministic classifier $\hat f$ such that for any $t\ge1$, with probability at least $1-e^{-t}$,
\[
\er_P(\hat f)\le r+C\bigg(\sqrt{\frac{rt}{m}}+\frac tm\bigg).
\]
\end{lemma}

\begin{proof}
For every $x\in\cX$, we partition $[0,1)$ into consecutive intervals of lengths $g(y\mid x)$, one for each label $y$ in the given list. For $u\in[0,1)$, let $f_u$ be the classifier that predicts at every point $x$ the label whose interval contains $u$. Note that we use the \emph{same} number $u$ for all points. For any example $z=(x,y)$, the average of $\ell(f_u,z)$ over all $u\in[0,1)$ is equal to $1-g(y\mid x)=\ell(g,z)$. Given a sample $\bz$ of $m$ i.i.d.\ examples from $P$, the learner outputs $\hat f:=f_u$, where $u$ is the smallest number that minimizes $\er_{\bz}(f_u)$ (it suffices to consider zero and the endpoints of the intervals for the points in the sample). In particular,
\[
\er_{\bz}(\hat f)\le\int_0^1\er_{\bz}(f_u)\,du=\er_{\bz}(g).
\]

It remains to compare the error rates of the classifiers $f_u$ under $P$ with those on the sample. For $z=(x,y)$, let $[a(z),b(z))$ be the interval of the correct label $y$ at the point $x$ (or $[0,0)$ if $y$ is not in the list). Then, $f_u$ makes a mistake on $z$ if and only if $u<a(z)$ or $u\ge b(z)$. This gives two events for every $u$, and both families are \emph{nested}: as $u$ increases, the first event becomes smaller and the second one becomes larger. Let $P_m$ denote the uniform distribution on $\bz$. We claim that for each of the two families and for any $0<\lambda\le\frac12$ and $s>0$, with probability at least $1-e^{-s}$, all events $A$ in the family satisfy
\begin{equation}\label{eq:nested}
(1-\lambda)P(A)\le P_m(A)+\frac s{\lambda m}.
\end{equation}

By approximation, it suffices to prove the claim for finite families $A_1\subseteq\dots\subseteq A_k$. (This yields the claim for all rational numbers $u\in[0,1)$, and hence for all $u\in[0,1)$ by letting rational numbers decrease to $u$.) Let $p_i:=P(A_i)$, and let $N_i$ be the number of examples in $\bz$ that belong to $A_i$. We may assume that $p_i<1$ for all $i\in[k]$, since otherwise $N_i=m$ almost surely. Let
\[
W_i:=(1-\lambda)^{N_i}\bigg(1+\frac{\lambda p_i}{1-p_i}\bigg)^{m-N_i}.
\]
We first show that $W_1,\dots,W_k$ is a martingale. Suppose that for some $i<k$, we know which examples belong to $A_1,\dots,A_i$. Then, each of the remaining $m-N_i$ examples belongs to $A_{i+1}$ independently with probability $\frac{p_{i+1}-p_i}{1-p_i}$. Since
\[
\frac{p_{i+1}-p_i}{1-p_i}\,(1-\lambda)+\frac{1-p_{i+1}}{1-p_i}\bigg(1+\frac{\lambda p_{i+1}}{1-p_{i+1}}\bigg)=1+\frac{\lambda p_i}{1-p_i},
\]
the conditional expectation of $W_{i+1}$ is equal to $W_i$. In the same way, we get $\E[W_1]=1$. By Doob's maximal inequality, with probability at least $1-e^{-s}$, we have $W_i\le e^s$ for all $i\in[k]$. On the other hand, the inequality $\log x\ge1-\frac1x$ implies that
\[
\log W_i\ge-\frac{\lambda N_i}{1-\lambda}+\frac{\lambda p_i(m-N_i)}{1-p_i+\lambda p_i}
=\frac{\lambda\big((1-\lambda)mp_i-N_i\big)}{(1-\lambda)(1-p_i+\lambda p_i)}.
\]
If \eqref{eq:nested} does not hold for $A_i$, then the right-hand side is greater than $s$. This proves the claim.

We now apply the claim to both families. Moreover, \eqref{eq:mgf} and Markov's inequality imply that with probability at least $1-e^{-s}$, we have $\er_{\bz}(g)\le(1+\lambda)r+\frac s{\lambda m}$, where we used that $e^\lambda-1\le\lambda+\lambda^2$. Thus, with probability at least $1-3e^{-s}$,
\[
(1-\lambda)\er_P(\hat f)\le\er_{\bz}(\hat f)+\frac{2s}{\lambda m}\le\er_{\bz}(g)+\frac{2s}{\lambda m}\le(1+\lambda)r+\frac{3s}{\lambda m}.
\]
Since $\frac{1+\lambda}{1-\lambda}\le1+4\lambda$, we get $\er_P(\hat f)\le r+4\lambda r+\frac{6s}{\lambda m}$, and the lemma follows by setting $s:=t+\log3$ and $\lambda:=\frac12\sqrt{s/(mr+s)}$.
\end{proof}

We are now ready to prove \cref{thm:agnostic}.

\begin{proof}[Proof of \cref{thm:agnostic}]
We first define a symmetric learner $\cA$. Given $k-1$ examples, $\cA$ must predict the label of a point $x$, which we regard as part of a $k$-th example. If $k<3$, then $\cA$ predicts a fixed label. Otherwise, let $m:=\floor{k/3}$. We choose a uniformly random sequence of $3m$ distinct elements of $[k]$ together with a uniformly random partition of its entries into sets $I$, $S$, and $T$ of size $m$, conditioned on the event that the $k$-th example is assigned to $T$. Then, we run the learner from \cref{prop:finite} on the chosen examples and predict the label of $x$ according to its output $\hat g$. This is possible because the learner is not given the labels $y_j$ with $j\in T$. Also note that it does not know which of the points in $T$ is $x$. The distribution $\cA(z_1,\dots,z_{k-1})(\cdot\mid x)$ is defined by averaging over all random choices. In particular, it does not depend on the order of the $k-1$ examples.

We claim that for any $k\in\N$ and any sequence $\bz\in\cZ^k$,
\begin{equation}\label{eq:looagnostic}
\loo_{\cA}(\bz)\le\min_{h\in\cH}\er_{\bz}(h)+C\bigg(\sqrt{\frac{\dN}k}+\frac{\dDS}k\bigg).
\end{equation}

This is trivial if $k<3$, so assume that $k\ge3$. By definition, $\loo_{\cA}(\bz)$ is the expected loss at a uniformly random element $i\in[k]$, where the sequence and the partition are chosen conditioned on the event that $i$ is assigned to $T$. Since each $i\in[k]$ is assigned to $T$ with the same probability $m/k$, we can equivalently first choose the sequence and the partition without any condition, and then choose $i$ uniformly at random among the $m$ elements that are assigned to $T$. Therefore, $\loo_{\cA}(\bz)=\E[\er_T(\hat g)]$.

Now, let $h\in\cH$ be a hypothesis that minimizes $\er_{\bz}(h)$, and let $\bz'$ be the random sequence of $3m$ chosen examples. By applying \cref{prop:finite} to $\bz'$, we get
\[
\E[\er_T(\hat g)]\le\E[\er_{\bz'}(h)]+C\bigg(\sqrt{\frac{\dN}m}+\frac{\dDS}m\bigg)=\er_{\bz}(h)+C\bigg(\sqrt{\frac{\dN}m}+\frac{\dDS}m\bigg),
\]
since each $i\in[k]$ is contained in the chosen sequence with the same probability. As $m\ge k/5$, this proves \eqref{eq:looagnostic}.

It remains to apply \cref{lem:conversion,lem:rounding}. Let $z_1,\dots,z_n$ be i.i.d.\ examples from $P$. If $n=1$, we simply predict a fixed label. Otherwise, let $M:=\floor{n/2}$. We use the first $M$ examples to construct the classifier $\bar g$ from \cref{lem:conversion}, and we then apply \cref{lem:rounding} to $\bar g$ and the next $M$ examples. We denote the resulting deterministic classifier by $\hat g$. Note that $\hat g$ does not depend on $\delta$.

Let $t:=\log(3/\delta)$. We may assume that $t\le M$, since otherwise the bound in the theorem is trivial. Let $K$ be the set of all $k\in\N$ with $M/2<k\le M$. By \eqref{eq:monotone}, the average of $\min_{h\in\cH}\er_{(z_1,\dots,z_k)}(h)$ over all $k\in K$ has expectation at most $\er_P(\cH)$. Moreover, changing one of the first $M$ examples changes this average by at most $2/M$. Using McDiarmid's inequality, we conclude that it is at most $\er_P(\cH)+\sqrt{2t/M}$ with probability at least $1-e^{-t}$. In this case, \eqref{eq:looagnostic} yields
\[
\frac1{|K|}\sum_{k\in K}\loo_{\cA}(z_1,\dots,z_k)\le\er_P(\cH)+C\bigg(\sqrt{\frac{\dN+t}M}+\frac{\dDS}M\bigg).
\]
We now use \cref{lem:conversion} with $\lambda:=\sqrt{t/M}$. Since the leave-one-out error rates are at most one, with probability at least $1-2e^{-t}$ we have
\[
\er_P(\bar g)\le\frac1{|K|}\sum_{k\in K}\loo_{\cA}(z_1,\dots,z_k)+10\sqrt{\frac tM}\le\er_P(\cH)+C\bigg(\sqrt{\frac{\dN+t}M}+\frac{\dDS}M\bigg).
\]

Finally, note that $\bar g$ is an average over finitely many random choices, for each of which the learner from \cref{prop:finite} outputs a mixture of finitely many deterministic predictions (see \eqref{eq:chain}). Therefore, for every point, we can list the possible predictions of $\bar g$ together with their probabilities, and \cref{lem:rounding} implies that except with probability $e^{-t}$, the error rate of $\hat g$ is at most $\er_P(\bar g)+C\sqrt{t/M}$. This completes the proof, since $3e^{-t}=\delta$, $M\ge n/3$, and $t\le C(\dN+\log(1/\delta))$.
\end{proof}

\section{Proof of the First-Order Bound}\label{sec:first-order}

In this section, we prove \cref{thm:first-order,thm:lower}. We begin with the upper bound. Let $\cH$ be a hypothesis class with finite DS dimension, let $P$ be a distribution over $\cZ$, and let $\tau:=\er_P(\cH)$. If $\dN=0$, then the classifier from the beginning of \cref{sec:agnostic} has error rate at most $\tau$. We therefore assume that $1\le\dN\le\dDS<\infty$. Let $\cA$ be a learner satisfying the guarantee of \cref{thm:agnostic} for each of the classes $\cH^{(b)}$ defined below, with the same constant $C_0\ge1$ for all $b$.

Recall the idea from the introduction. When $\tau$ is small and positive, we would like to take groups of $b$ examples, where $b$ is of order $1/\tau$. A hypothesis with error rate $\tau$ then labels an entire group correctly with probability $(1-\tau)^b$, which is bounded away from zero. We will see that a similar statement holds for our benchmark even if no such hypothesis exists.

A sample of size $n$ contains about $n/b$ disjoint groups of $b$ examples. By \cref{lem:groups} below, passing to groups preserves $\dN$ and at most doubles $\dDS$. Therefore, if we train $\cA$ on the groups, then for constant $\delta$, its output labels a new group correctly with probability at least $(1-\tau)^b$, up to an additive loss of order $\sqrt{b\dN/n}+b\dDS/n$. Now, suppose that we could turn a classifier that labels a group correctly with probability $p$ into a classifier that labels a single example correctly with probability $p^{1/b}$. As long as $p$ is bounded away from zero, taking the $b$-th root divides the above loss by a factor of order $b$. The excess error would then be of order
\[
\frac1b\bigg(\sqrt{\frac{b\dN}n}+\frac{b\dDS}n\bigg)=\sqrt{\frac{\dN}{bn}}+\frac{\dDS}n.
\]
As $1/b$ is of order $\tau$, this is the desired bound.

The main difficulty lies in the last step. The output of $\cA$ need not come from a hypothesis that labels each example separately. In particular, the label of one example may depend on the entire group, and the mistakes on different examples need not be independent. For instance, consider a classifier that is correct on the entire group with probability $p$ and incorrect on all $b$ examples otherwise. Then, a random example of the group is labeled correctly only with probability $p$ instead of $p^{1/b}$. Our solution is to use some additional labeled examples: we will predict the label of a new point from the predictions of the classifier on groups that consist of this point and others whose labels we already know.

\subsection{Learning on Groups}\label{sec:groups}

For $b\in\N$, a \textbf{group} is a sequence of $b$ examples, which we view as a single example that consists of a point in $\cX^b$ and a label in $\cY^b$. In the same way, we view $P^b$ as a distribution over $\cX^b\times\cY^b$. For any $h\in\cH$, we define a hypothesis $h^{(b)}$ on $\cX^b$ by $h^{(b)}(x_1,\dots,x_b):=(h(x_1),\dots,h(x_b))$ if $h$ is defined at each of the points $x_1,\dots,x_b$, and we leave it undefined otherwise. Thus, $h^{(b)}$ is correct on a group if and only if $h$ is correct on each of its examples. Let $\cH^{(b)}:=\{h^{(b)}:h\in\cH\}$ denote the resulting class. Clearly, a sequence of groups is realizable by $\cH^{(b)}$ if and only if the concatenated sequence of examples is realizable by $\cH$. Although the number of labels grows exponentially with $b$, the following lemma shows that the dimensions hardly change (for the DS dimension, see also \cite{Li26}).

\begin{lemma}\label{lem:groups}
Suppose that $1\le\dDS(\cH)<\infty$. Then, for every $b\in\N$, the following holds.
\begin{enumerate}[label=(\alph*),topsep=0pt,itemsep=0pt]
\item $\dN(\cH^{(b)})=\dN(\cH)$.
\item $\dDS(\cH^{(b)})\le2\dDS(\cH)-1$.
\item $1-\er_{P^b}(\cH^{(b)})\ge(1-\er_P(\cH))^b$.
\end{enumerate}
\end{lemma}

\begin{proof}
We begin with (a). Consider a sequence of $k$ points in $\cX^b$ that is N-shattered by $\cH^{(b)}$. For any $i\in[k]$, the two labels of the $i$-th point are different words in $\cY^b$, so that we may choose a coordinate in which they differ and take the same coordinate of the $i$-th point. The resulting sequence of $k$ points in $\cX$ is N-shattered by $\cH$. In the other direction, if the points $x_1,\dots,x_k$ are N-shattered by $\cH$, then the groups $(x_1,\dots,x_1),\dots,(x_k,\dots,x_k)$ are N-shattered by $\cH^{(b)}$.

Let us now prove (b). Let $V$ be a pseudo-cube of dimension $k$ contained in the projection of $\cH^{(b)}$ to a sequence of $k$ points in $\cX^b$. By concatenating the $k$ letters (which are words in $\cY^b$), we can view $V$ as a finite subset of $\cY^{kb}$ contained in a projection of $\cH$. In particular, its DS dimension as a subset of $\cY^{kb}$ is at most $\dDS$. By \cref{lem:span}, the space $\R^V$ has a basis of $|V|$ functions, each of which depends on at most $\dDS$ of the $kb$ coordinates, and hence on at most $\dDS$ of the $k$ original letters. Moreover, we can choose the constant function one as one of the basis functions, and it does not depend on any letter.

Now, fix $i\in[k]$. As in the proof of \cref{lem:loo}, the basis functions that do not depend on the $i$-th letter are linearly independent functions of $w_{-i}$, and thus there are at most $|V_{-i}|$ of them. Since any element of $V$ has an $i$-neighbor in $V$, we have $|V_{-i}|\le|V|/2$. Thus, at least $|V|/2$ of the basis functions depend on the $i$-th letter. Counting the pairs of a basis function and a letter on which it depends yields $k|V|/2\le\dDS(|V|-1)<\dDS|V|$. Therefore, $k\le2\dDS-1$.

It remains to prove (c). Let $\bz\sim P^{bn}$, let $h\in\cH$ be a hypothesis that minimizes $\er_{\bz}(h)$, and let $N:=bn(1-\er_{\bz}(h))$ be the number of examples in $\bz$ on which $h$ is correct. We divide $\bz$ into $n$ groups uniformly at random. Given $\bz$, each group consists of $b$ uniformly random distinct examples. Thus, $h^{(b)}$ is correct on it with probability $\binom Nb/\binom{bn}b$. In particular, the expected fraction of the groups that are labeled correctly by the best hypothesis in $\cH^{(b)}$ is at least this large. Since the $n$ groups are i.i.d.\ examples from $P^b$, it follows from \eqref{eq:benchmark} that
\[
1-\er_{P^b}(\cH^{(b)})\ge\lim_{n\to\infty}\E\bigg[\binom Nb\bigg/\binom{bn}b\bigg]=(1-\tau)^b,
\]
where we used that $N/(bn)$ converges to $1-\tau$ in probability and that the ratio of the binomial coefficients is at most one and differs from $(N/(bn))^b$ by $o(1)$, uniformly in $N$.
\end{proof}

A classifier for groups is a function $f:\cX^b\to\cY^b$. The \textbf{success probability} of $f$ is $1-\er_{P^b}(f)$, i.e., the probability that $f$ labels all $b$ examples in a new group correctly. By \cref{lem:groups}, if we train $\cA$ for the class $\cH^{(b)}$ on $N$ i.i.d.\ groups, then for any $\delta'\in(0,1)$, the success probability $p$ of its output satisfies
\begin{equation}\label{eq:training}
p\ge(1-\tau)^b-C_0\bigg(\sqrt{\frac{\dN+\log(1/\delta')}N}+\frac{2\dDS}N\bigg)
\end{equation}
with probability at least $1-\delta'$. We use only this guarantee and the ability to query $f$ on groups of points.\footnote{In fact, by \cref{lem:benchmarks}, it suffices to assume that $\cA$ competes with the best hypothesis in $\cH^{(b)}$ under every distribution with finite support.}

\subsection{Predicting One Missing Label}\label{sec:erasures}

In this section, we study the combinatorial problem behind the $b$-th root. Let $1\le b\le k$ and let $y\in\cY^k$ be an unknown word. For us, its letters are the labels of $k$ given points, and a classifier for groups predicts any $b$ of them at once. Suppose that the letters of $y$ in a uniformly random set $B\subseteq[k]$ of size $b$ are erased. A \textbf{decoder} is a (possibly randomized) algorithm which, given $B$ and the remaining letters of $y$, predicts all erased letters. For a fixed decoder, let $p(y)$ denote the probability (over the choice of $B$ and the randomness of the decoder) that all of its predictions are correct. The following lemma shows that we can do much better if only \emph{one} letter is erased.

\begin{lemma}\label{lem:erasures}
For any decoder, there exists a function $\psi:[k]\times\cY^{k-1}\to\cY$ such that for any $y\in\cY^k$, we have $\psi(i,y_{-i})=y_i$ for at least $\floor{k\,p(y)^{1/b}}$ indices $i\in[k]$.
\end{lemma}

\begin{proof}
By \cref{lem:hall}, it suffices to show that any finite set $F\subseteq\cY^k$ satisfies
\begin{equation}\label{eq:erasures}
\sum_{y\in F}k\,p(y)^{1/b}\le\sum_{i=1}^k|F_{-i}|.
\end{equation}
We may assume that $F$ is nonempty and that $p(y)>0$ for all $y\in F$, since removing the other words from $F$ does not change the left-hand side and does not increase the right-hand side.

The main idea is to compare the given decoder with another decoder that is based on random scores. For any $i\in[k]$ and any label $a$ that occurs in a word in $F$, let $U_{i,a}$ be an independent uniformly random number in $[0,1]$. Given a vector $\theta\in[0,\infty)^F$, we define the score of a word $y\in F$ as
\[
S_y:=\theta_y+\sum_{i=1}^kU_{i,y_i}.
\]
If some letters are erased, then the new decoder outputs the word with the highest score among all words in $F$ that agree with the remaining letters. Almost surely, no two words have the same score, so this word is unique. If there is no such word, then the prediction is arbitrary. Later, we will choose $\theta$ such that the new decoder is almost as good as the given one on every word in $F$.

Let $P_y(\theta)$ denote the probability that the new decoder is correct on $y$ if the letters in a uniformly random set $B$ of size $b$ are erased, and let $s_i(y)$ denote the probability (for the same vector $\theta$) that it is correct on $y$ if only the $i$-th letter is erased. Note that the \emph{same} scores are used in both cases, which allows us to relate these probabilities.

We first show that any $y\in F$ satisfies
\begin{equation}\label{eq:maclaurin}
P_y(\theta)\le\bigg(\frac1k\sum_{i=1}^ks_i(y)\bigg)^b.
\end{equation}
If the new decoder is correct on $y$ when the letters in $B$ are erased, then for any $i\in B$, it is also correct on $y$ when only the $i$-th letter is erased, because there are fewer words to compare with. Moreover, the latter events are independent for different $i\in B$. Indeed, if a word $y'\in F$ differs from $y$ only in the $i$-th letter, then $S_y-S_{y'}=\theta_y-\theta_{y'}+U_{i,y_i}-U_{i,y'_i}$, which depends only on the random numbers with first index $i$. Thus, $P_y(\theta)$ is at most the average of $\prod_{i\in B}s_i(y)$ over all sets $B\subseteq[k]$ of size $b$, which together with Maclaurin's inequality proves \eqref{eq:maclaurin}.

Next, we choose the vector $\theta$. We claim that for any $\epsilon\in(0,1)$, there exists a vector $\theta\in[0,\infty)^F$ such that
\begin{equation}\label{eq:offsets}
P_y(\theta)\ge(1-\epsilon)\,p(y)\qquad\text{for all }y\in F.
\end{equation}
To find such a vector, we use a function whose partial derivatives are the probabilities $P_y(\theta)$. For $B\subseteq[k]$, let $y_{-B}$ denote the word obtained from $y$ by deleting the letters in $B$, and let $F_{-B}:=\{y_{-B}:y\in F\}$. For $\theta\in[0,\infty)^F$, we define
\[
\Psi(\theta):=\E\bigg[\sum_{v\in F_{-B}}\max_{y\in F:\,y_{-B}=v}S_y\bigg],
\]
where the expectation is over $B$ and the random numbers $U_{i,a}$.

For fixed $B$ and $v$, the given decoder is correct on at most one of the words $y\in F$ with $y_{-B}=v$, so that the corresponding probabilities sum to at most one. Since $S_y\ge\theta_y\ge0$, the maximum is at least the sum of the numbers $\theta_y$ weighted by these probabilities. Summing over $v$ and taking the expectation over $B$ yields $\Psi(\theta)\ge\sum_{y\in F}p(y)\theta_y$, and therefore
\[
\Psi(\theta)-(1-\epsilon)\sum_{y\in F}p(y)\theta_y\ge\epsilon\sum_{y\in F}p(y)\theta_y.
\]
As $p(y)>0$ for all $y\in F$, the right-hand side tends to infinity as $\|\theta\|\to\infty$. Thus, the continuous function on the left-hand side attains its minimum over $[0,\infty)^F$ at some $\theta$.

At this minimum, increasing a coordinate $\theta_y$ does not decrease the value of the function, so its right derivative with respect to $\theta_y$ is nonnegative. For any given $B$, exactly one of the maxima in the definition of $\Psi$ involves $S_y$, namely the one for $v=y_{-B}$. Almost surely, its derivative with respect to $\theta_y$ is one if the new decoder is correct on $y$ and zero otherwise. Since this maximum is $1$-Lipschitz in $\theta_y$, we can use dominated convergence to conclude that the right derivative of $\Psi$ with respect to $\theta_y$ is $P_y(\theta)$. Therefore, $P_y(\theta)-(1-\epsilon)\,p(y)\ge0$, which proves \eqref{eq:offsets}.

Finally, let $i\in[k]$ and $v\in F_{-i}$. If only the $i$-th letter is erased, then the new decoder is correct on exactly one of the words $y\in F$ with $y_{-i}=v$. Thus, $\sum_{y\in F}s_i(y)=|F_{-i}|$. Together with \eqref{eq:maclaurin} and \eqref{eq:offsets}, this implies that
\[
\sum_{y\in F}k\,\big((1-\epsilon)\,p(y)\big)^{1/b}\le\sum_{y\in F}\sum_{i=1}^ks_i(y)=\sum_{i=1}^k|F_{-i}|,
\]
and \eqref{eq:erasures} follows by letting $\epsilon\to0$.
\end{proof}

\subsection{From Groups to Single Examples}\label{sec:extraction}

We now use \cref{lem:erasures} to turn a classifier for groups into a classifier for single examples. We will repeatedly use that any $0<x\le y\le1$ satisfy
\begin{equation}\label{eq:root}
y^{1/b}-x^{1/b}\le1-\Big(\frac xy\Big)^{1/b}\le\frac1b\log\frac yx\le\frac{y-x}{bx},
\end{equation}
since $1-e^{-s}\le s$ and $\log s\le s-1$ for any $s>0$.

\begin{lemma}\label{lem:extraction}
There exists a universal constant $C_1$ such that the following holds. Let $f$ be a classifier for groups of $b$ examples with success probability $p$. Given $f$ and $M$ i.i.d.\ examples from $P$, a learner can construct a randomized classifier $g$ with finitely many possible predictions at each point such that for any $t\ge1$, if $p\ge\frac38$ and $M\ge C_1bt$, then with probability at least $1-2e^{-t}$,
\[
\er_P(g)\le1-p^{1/b}+C_1\sqrt{\frac t{bM}}.
\]
\end{lemma}

\begin{proof}
We construct a symmetric learner $\cA'$ with small leave-one-out error rates and then apply \cref{lem:conversion}. For $k\ge b$ and $\bz=((x_1,y_1),\dots,(x_k,y_k))\in\cZ^k$, let $p(\bz)$ denote the probability that $f$ is correct on a group of $b$ examples of $\bz$ with distinct indices (chosen and ordered uniformly at random). For fixed points $x_1,\dots,x_k$, the classifier $f$ gives rise to a decoder as in \cref{sec:erasures}: if the labels $y_i$ with $i\in B$ are erased, we arrange the points $x_i$ with $i\in B$ in a uniformly random order and use $f$ to predict their labels. All predictions are correct with probability $p(\bz)$. Note that the decoder depends only on $f$ and on the points. Therefore, by \cref{lem:erasures}, there is a single function which, for every sequence of labels, correctly predicts $y_i$ from the other labels for at least $\floor{k\,p(\bz)^{1/b}}$ indices $i\in[k]$.

If $\cY$ is infinite, we still have to explain how the learner can find such a function. Let $D$ be the finite set of all labels that occur in the predictions of $f$ on sequences $(x_{i_1},\dots,x_{i_b})$ with distinct indices $i_1,\dots,i_b\in[k]$. For every set $T\subseteq[k]$ of size at least $b$, we apply \cref{lem:erasures} to the points $x_j$ with $j\in T$, with $D$ in place of $\cY$. Since $D$ is finite, we can find the resulting function by a finite search. To make the choice unique, we order the labels in $D$ by their first occurrence in the predictions and take the first suitable function in lexicographic order. If the label $y_i$ is missing, we use the function for the set $\{i\}\cup\{j\ne i:y_j\in D\}$, or a fixed label if this set has fewer than $b$ elements.

To see that this is sufficient, let $T:=\{j\in[k]:y_j\in D\}$ and $r:=|T|$. A group can only be labeled correctly if all of its labels belong to $D$. Therefore, we have $p(\bz)=0$ if $r<b$, in which case there is nothing to show. Otherwise, let $q$ be the probability that $f$ is correct on a uniformly random group of $b$ distinct examples with indices in $T$. Then,
\[
p(\bz)=q\cdot\binom rb\bigg/\binom kb\le q\Big(\frac rk\Big)^b.
\]
If $y_i$ is missing for some $i\in T$, then we use the function for the set $T$. Thus, our predictions are correct for at least $\floor{r\,q^{1/b}}\ge\floor{k\,p(\bz)^{1/b}}$ indices $i\in T$, as required.

Given $k-1$ examples and a point $x$, the learner $\cA'$ arranges all $k$ points in a uniformly random order and predicts the label of $x$ in this way. Formally, the output of $\cA'$ is defined by averaging over this order. If $k<b$, then it predicts a fixed label. Clearly, $\cA'$ is symmetric. Moreover, $p(\bz)$ does not depend on the order of the examples in $\bz$, and therefore
\begin{equation}\label{eq:looroot}
\loo_{\cA'}(\bz)\le1-p(\bz)^{1/b}+\frac1k\qquad\text{for all }k\ge b\text{ and }\bz\in\cZ^k.
\end{equation}

Now, let $z_1,\dots,z_M$ be i.i.d.\ examples from $P$ with $M\ge128bt$, let $K:=\{k\in\N:M/2<k\le M\}$, and let $p_k:=p(z_1,\dots,z_k)$ for $k\in K$. We claim that with probability at least $1-e^{-t}$,
\begin{equation}\label{eq:prefixes}
p_k\ge p-\sqrt{\frac{2bt}M}\qquad\text{for all }k\in K.
\end{equation}

To bound all of these numbers at once, we express them as conditional expectations of a single random variable. Let $k_0$ be the smallest element of $K$ and let $N:=\floor{k_0/b}$. Since $k_0>M/2\ge b$, we have $N\ge\frac M{4b}$. We divide the first $Nb$ examples into $N$ consecutive groups and let $\bar p$ be the fraction of these groups that are labeled correctly by $f$. Then, $\bar p$ is an average of $N$ independent indicators with expectation $p$. For $k\in K$, recall the $\sigma$-algebra $\cS_k$ from the proof of \cref{lem:conversion}. Given $\cS_k$, each of the $N$ groups is a uniformly random sequence of $b$ distinct examples among $z_1,\dots,z_k$. Therefore, we have $\E[\bar p\mid\cS_k]=p_k$, and for any $s>0$, Jensen's inequality yields
\[
e^{s(p-p_k)}\le\E\big[e^{s(p-\bar p)}\,\big|\,\cS_k\big].
\]
The right-hand side is a martingale if $k$ decreases from $M$ to $k_0$, because $\cS_k\subseteq\cS_{k-1}$. Using Doob's maximal inequality and Hoeffding's lemma, we get
\[
\Pr\Big[\min_{k\in K}p_k\le p-a\Big]\le e^{-sa}\E\big[e^{s(p-\bar p)}\big]\le e^{-sa+s^2/(8N)}
\]
for any $a>0$. Choosing $s=4Na$ and $a=\sqrt{t/(2N)}\le\sqrt{2bt/M}$ proves \eqref{eq:prefixes}.

Assume that \eqref{eq:prefixes} holds. Since $p\ge\frac38$ and $M\ge128bt$, we have $p_k\ge\frac14$ for every $k\in K$. Therefore,
\[
p^{1/b}-p_k^{1/b}\le\frac4b\sqrt{\frac{2bt}M}\le6\sqrt{\frac t{bM}},
\]
where the first inequality follows from \eqref{eq:root} if $p_k<p$ and is trivial otherwise. Moreover, $\frac1k\le\frac2M\le\sqrt{\frac t{bM}}$. Together with \eqref{eq:looroot}, this shows that all leave-one-out error rates $\loo_{\cA'}(z_1,\dots,z_k)$ with $k\in K$ are at most
\[
u:=1-p^{1/b}+7\sqrt{\frac t{bM}}\le\frac1b\log\frac83+\frac7b\sqrt{\frac{bt}M}\le\frac2b,
\]
where the first inequality again follows from \eqref{eq:root}. Let $g$ be the classifier $\bar g$ from \cref{lem:conversion} for the learner $\cA'$ and the $M$ examples. Note that $g$ does not depend on $t$. Applying the lemma with $\lambda:=\sqrt{bt/M}$, we conclude that with probability at least $1-2e^{-t}$,
\[
\er_P(g)\le(1+2\lambda)\,u+\frac{8t}{\lambda M}\le u+\frac{4\lambda}b+\frac{8t}{\lambda M}=u+12\sqrt{\frac t{bM}}.
\]
This completes the proof with $C_1=128$.
\end{proof}

\subsection{Choosing the Size of the Groups}\label{sec:choice}

It remains to choose the size $b$ of the groups. We would like to take $b$ of order $1/\tau$, but we do not know $\tau$. However, if the error rate of a classifier is about $\tau$, then we expect it to make about $b\tau$ mistakes on $b$ new examples. This suggests trying all powers of two and keeping the largest $b$ for which we observe at most one mistake per $4b$ examples, on average. It is important here that we test the resulting classifiers on \emph{single} examples and not on groups. In this way, we have as many independent observations as there are examples in the validation sample, even for large $b$. This allows us to choose $b$ without knowing $\tau$ or $\delta$. In the binary case, the learner in \cite{MQZ26} does not need to know these parameters either.

\begin{proof}[Proof of \cref{thm:first-order}]
Let $M:=\floor{n/4}$. If $M=0$, we output a constant classifier. Otherwise, we divide the sample into four parts of size $M$, ignoring the remaining examples. For each $b\in\{1,2,4,\dots\}$ with $b\le M$, we proceed as follows.
\begin{enumerate}[label=(\arabic*),topsep=0pt,itemsep=0pt]
\item We form $\floor{M/b}$ disjoint groups of size $b$ from the first part and train $\cA$ for the class $\cH^{(b)}$ on them. Let $f_b$ be its output and $p_b$ its success probability.
\item We use $f_b$ and the second part to construct the classifier $g_b$ from \cref{lem:extraction}. For $b=1$, we simply take $g_1:=f_1$. Let $r_b:=\er_P(g_b)$.
\item Let $\hat r_b$ be the empirical error rate of $g_b$ on the third part.
\end{enumerate}
Let $\hat b$ be the largest $b$ with $\hat r_b\le1/(4b)$, or set $\hat b:=1$ if no such $b$ exists. Finally, we use the fourth part to turn $g_{\hat b}$ into a deterministic classifier $\hat g$ by \cref{lem:rounding}. This is possible because each $g_b$ is an average of finitely many predictions, which can be computed by querying $f_b$ on finitely many groups. Note that we train $\cA$ at most $1+\log_2n$ times.

Let $t:=\log(32/\delta)$ and choose $c>0$ so that $(24C_0+C_1)\sqrt c=1/16$, where $C_1=128$ is the constant from \cref{lem:extraction}. We may assume that $n\ge4$ and $\dDS+t\le cM$, since otherwise the bound is trivial. Let
\begin{equation}\label{eq:range}
\beta:=\max\bigg\{1,\min\Big\{\frac1{2\tau},\frac{cM}{\dDS+t}\Big\}\bigg\},
\end{equation}
where $1/(2\tau)$ is understood to be infinite if $\tau=0$. Note that $1\le\beta\le cM/(\dDS+t)\le M$, so that the algorithm considers all powers of two up to $\beta$. Let $b_*$ be the largest power of two at most $\beta/8$, or $b_*:=1$ if $\beta<8$. We will show that $\hat b\ge b_*$ with high probability. Since $\beta<16b_*$, there are at most four powers of two between $b_*$ and $\beta$, and for these sizes, we can bound the error rate of $g_b$ directly. For $b>\beta$, it is sufficient that $g_b$ has passed the test, because even twice the threshold $1/(4b)$ is then at most $\tau+(\dDS+t)/(2cM)$.

\emph{Training and extraction.} Fix a power of two $b\in[b_*,\beta]$. Since $\floor{M/b}\ge M/(2b)$, it follows from \eqref{eq:training} that with probability at least $1-e^{-t}$,
\[
p_b\ge(1-\tau)^b-\epsilon_b,\qquad
\epsilon_b:=4C_0\bigg(\sqrt{\frac{b(\dN+t)}M}+\frac{b\dDS}M\bigg)\le8C_0\sqrt c\le\frac18.
\]
If $b>1$, then $b\tau\le\frac12$, and hence $p_b\ge1-b\tau-\epsilon_b\ge\frac38$ on this event. Since also $C_1bt\le C_1cM\le M$, we can apply \cref{lem:extraction} to $f_b$, which is independent of the second part of the sample. Therefore, with probability at least $1-3e^{-t}$,
\begin{equation}\label{eq:extracted}
r_b\le1-p_b^{1/b}+C_1\sqrt{\frac t{bM}}
\le\tau+\frac{3\epsilon_b}b+C_1\sqrt{\frac t{bM}}\le\tau+\frac1{16b}.
\end{equation}
Here, the second inequality follows from \eqref{eq:root} if $p_b<(1-\tau)^b$ and is trivial otherwise, and the last inequality follows from the choice of $c$. For $b=1$, the same bound holds, since $r_1=1-p_1$. Thus, except with probability $12e^{-t}$, \eqref{eq:extracted} holds for all powers of two $b\in[b_*,\beta]$.

\emph{Validation.} We condition on the first two parts of the sample and on the training runs. Then, each $\hat r_b$ is an average of $M$ independent losses in $[0,1]$ with expectation $r_b$. We first show that $\hat b\ge b_*$ with high probability, which is trivial if $b_*=1$. If $b_*>1$ and \eqref{eq:extracted} holds for $b=b_*$, then $r_{b_*}\le\frac1{8b_*}$, since $b_*\tau\le\frac1{16}$. By the multiplicative Chernoff bound (see \eqref{eq:mgf}), the probability of $\hat r_{b_*}>\frac1{4b_*}$ is then at most $e^{-M/(24b_*)}\le e^{-t}$.

On the other hand, it is unlikely that a classifier with a much larger error rate passes the test. Indeed, if $r_b>\frac1{2b}+\frac{8t}M$, then another Chernoff bound yields
\[
\Pr\Big[\hat r_b\le\frac1{4b}\Big]\le\Pr\Big[\hat r_b\le\frac{r_b}2\Big]\le e^{-Mr_b/8}\le e^{-M/(16b)-t}.
\]
Since $M/b\ge1$ doubles as we go from one size to the next smaller one, the sum of these bounds over all $b$ is at most $e^{-t}\sum_{j\ge0}e^{-2^j/16}\le16e^{-t}$, where we used that $2^j\ge j+1$.

Altogether, with probability at least $1-29e^{-t}$, we have $\hat b\ge b_*$ and the following bounds hold. If $\hat b>\beta$, then $\hat b>1$, so that $g_{\hat b}$ has passed the test, and it follows from \eqref{eq:range} that
\[
r_{\hat b}\le\frac1{2\hat b}+\frac{8t}M\le\tau+C\frac{\dDS+t}M.
\]
If $b_*\le\hat b\le\beta$, then the second inequality of \eqref{eq:extracted} and the definition of $\epsilon_{\hat b}$ imply that
\[
r_{\hat b}\le\tau+C\bigg(\sqrt{\frac{\dN+t}{b_*M}}+\frac{\dDS}M\bigg)
\le\tau+C\bigg(\sqrt{\frac{\tau(\dN+t)}M}+\frac{\dDS+t}M\bigg),
\]
where we used $1/b_*<16/\beta\le 32\tau+16(\dDS+t)/(cM)$ and $\dN\le\dDS$.

\emph{The final prediction.} By \cref{lem:rounding}, with probability at least $1-e^{-t}$,
\[
\er_P(\hat g)\le r_{\hat b}+C\bigg(\sqrt{\frac{r_{\hat b}t}M}+\frac tM\bigg).
\]
If $r_{\hat b}\le\tau+E$ for some $E\ge0$, then $\sqrt{r_{\hat b}t/M}\le\sqrt{\tau t/M}+(E+t/M)/2$. Applying this to either of the above bounds proves the theorem, since $30e^{-t}\le\delta$, $M\ge n/7$ for $n\ge4$, and $\dN\ge1$.
\end{proof}

If $\tau$, $\delta$, $\dDS$, and $C_0$ are known, then we can compute $b_*$ in advance. In this case, it suffices to train $\cA$ once, namely for the class $\cH^{(b_*)}$, and to apply \cref{lem:rounding} directly to $g_{b_*}$. The same bound then follows from \eqref{eq:extracted}.

\paragraph{Randomized predictions.}
Suppose that the given learner satisfies the error bound in \cref{thm:agnostic}, but that it outputs a randomized classifier. Then, we can still obtain the bound in \cref{thm:first-order} with a randomized classifier, even if we can only draw independent predictions from the trained classifiers. To this end, we omit the final application of \cref{lem:rounding}, and we estimate $r_b$ on the third part of the sample by drawing one prediction for each example. The above validation argument remains valid.

In \cref{lem:extraction}, let $p(\bz)$ now also average over the randomness of $f$. For each sequence of $b$ distinct indices, we record $k^2$ independent predictions of $f$, and the decoder picks one of them uniformly at random. If $\tilde p$ denotes the fraction of correct predictions among all recorded ones, then \cref{lem:erasures} allows us to predict at least $\floor{k\tilde p^{1/b}}$ single labels correctly. In the leave-one-out error rate, we may use the same recorded predictions for all $k$ erased labels because we only average the expected losses. We have $\E[\tilde p]=p(\bz)$ and $\E|\tilde p-p(\bz)|\le\frac1{2k}$, since the variance of $\tilde p$ is at most $\frac1{4k^2}$. If $p(\bz)\ge\frac14$, this implies that
\[
p(\bz)^{1/b}-\E[\tilde p^{1/b}]\le\frac{\E|\tilde p-p(\bz)|}{p(\bz)}\le\frac2k,
\]
where we used that $u^{1/b}\ge u$ for $u:=\min\{1,\tilde p/p(\bz)\}$. Thus, we can use \eqref{eq:looroot} with $3/k$ instead of $1/k$. Since $3/k\le6/M\le\sqrt{t/(bM)}$, the rest of the proof goes through with the same constants, where $\bar p$ is now the average success probability of $f$ on the $N$ groups.

\subsection{The Lower Bound}\label{sec:lower}

Finally, we prove \cref{thm:lower}. The proof is based on well-known constructions \cite{DL95,DS14,DSBS15,HMZ24}, in which the learner does not see some of the labels or cannot distinguish them from noise.

\begin{proof}[Proof of \cref{thm:lower}]
Let $L:=\log(1/\delta)$ and note that $L\ge\log32>1$. Let $\hat g$ denote the output of the learner, which may now be a randomized classifier. We first assume that $\dDS\ge2$ and consider four families of distributions, which correspond to the terms $\frac{\dDS}n$, $\frac Ln$, $\sqrt{\frac{\tau\dN}n}$, and $\sqrt{\frac{\tau L}n}$ of the bound. In each family, we find a distribution $P$ under which the excess error $\er_P(\hat g)-\er_P(\cH)$ is large with probability greater than $\delta$.

Let $(x_1,\dots,x_{\dDS})$ be a sequence that is DS-shattered by $\cH$ and let $V$ be a pseudo-cube of dimension $\dDS$ contained in the projection of $\cH$ to this sequence. The points $x_1,\dots,x_{\dDS}$ are distinct because two $i$-neighbors in $V$ differ only in the $i$-th letter.

\emph{Many unseen labels.} Let $w:=\frac14\min\{1,\frac{\dDS-1}n\}$. For $v\in V$, let $P_v$ be the distribution of the example $(x_i,v_i)$, where $i=1$ with probability $1-w$ and $i$ is a uniformly random element of $\{2,\dots,\dDS\}$ otherwise. Then, $\er_{P_v}(\cH)=0$. Let $v$ be chosen uniformly at random from $V$. For any $i\ge2$, the point $x_i$ does not occur in the sample with probability at least $1-\frac{nw}{\dDS-1}\ge\frac34$. In this case, the sample depends only on the other letters of $v$. Given these letters, $v_i$ is uniformly distributed over at least two labels, since $v$ has an $i$-neighbor in $V$. Therefore, the average loss of $\hat g$ on the examples $(x_2,v_2),\dots,(x_{\dDS},v_{\dDS})$ has expectation at least $\frac34\cdot\frac12=\frac38$. Since it is also at most one, it is at least $\frac14$ with probability at least $\frac16>\delta$. Thus, there exists $v\in V$ such that with probability greater than $\delta$, the excess error under $P_v$ is at least
\begin{equation}\label{eq:lower1}
\frac w4=\frac1{16}\min\Big\{1,\frac{\dDS-1}n\Big\}.
\end{equation}

\emph{One unseen label.} Let $v,v'\in V$ be $2$-neighbors, let $w:=\frac14\min\{1,\frac Ln\}$, and consider the two distributions under which the point is $x_1$ with probability $1-w$ and $x_2$ with probability $w$, where the labels are given by $v$ and by $v'$, respectively. Again, some hypothesis in $\cH$ has zero error. With probability $(1-w)^n\ge e^{-2nw}\ge\sqrt\delta$, the point $x_2$ does not occur in the sample. In this case, the sample is the same under both distributions, while $\hat g$ assigns probability at most $\frac12$ to at least one of the labels $v_2$ and $v_2'$. Thus, under one of the distributions, with probability at least $\frac12\sqrt\delta>\delta$ the excess error is at least
\begin{equation}\label{eq:lower2}
\frac w2=\frac18\min\Big\{1,\frac Ln\Big\}.
\end{equation}

\emph{Noisy labels.} Let $\tau>0$, let $u_0,\dots,u_k$ be distinct points, and let $a_0$ and $a_1\ne b_1,\dots,a_k\ne b_k$ be labels such that the projection of $\cH$ to $(u_0,\dots,u_k)$ contains $\{a_0\}\times\{a_1,b_1\}\times\dots\times\{a_k,b_k\}$. For $0<\gamma\le\frac14$ and $\sigma\in\{-1,1\}^k$, let $P_\sigma$ be the following distribution. With probability $1-\tau$, the example is $(u_0,a_0)$. Otherwise, the point is $u_i$ for a uniformly random $i\in[k]$, and the label is $a_i$ with probability $\frac{1+\sigma_i\gamma}2$ and $b_i$ with probability $\frac{1-\sigma_i\gamma}2$. Some hypothesis in $\cH$ predicts $a_0$ at $u_0$ and the more likely label at all other points, so it attains the smallest possible error rate. Since $P_\sigma$ has finite support, $\er_{P_\sigma}(\cH)=\frac{1-\gamma}2\tau\le\tau$.

Let $\hat\sigma_i:=1$ if $\hat g(a_i\mid u_i)\ge\hat g(b_i\mid u_i)$ and $\hat\sigma_i:=-1$ otherwise. If $\hat\sigma_i\ne\sigma_i$, then $\hat g$ assigns probability at most $\frac12$ to the more likely label of $u_i$, and hence its expected loss at $u_i$ is at least $\frac12$. It follows that
\begin{equation}\label{eq:signs}
\er_{P_\sigma}(\hat g)-\er_{P_\sigma}(\cH)\ge\frac{\tau\gamma}{2k}\,\big|\{i\in[k]:\hat\sigma_i\ne\sigma_i\}\big|.
\end{equation}
Let $\sigma$ be chosen uniformly at random. Fix all the signs except $\sigma_i$. If we change $\sigma_i$, then the relative entropy between the two distributions of the sample is $\frac{n\tau}k\,\gamma\log\frac{1+\gamma}{1-\gamma}\le\frac{4n\tau\gamma^2}k$. Applying the Bretagnolle--Huber inequality \cite{BH79} to these two alternatives and averaging over the other signs gives
\begin{equation}\label{eq:testing}
\Pr[\hat\sigma_i\ne\sigma_i]\ge\frac14\exp\Big(-\frac{4n\tau\gamma^2}k\Big)\qquad\text{for all }i\in[k].
\end{equation}

We use this construction twice. First, assume that $\dN\ge2$. Let $u_0,\dots,u_k$ be an N-shattered sequence of size $\dN$ (i.e., $k=\dN-1$) and let $\gamma:=\frac14\min\{1,\sqrt{k/(n\tau)}\}$. By \eqref{eq:testing}, the fraction of the indices $i\in[k]$ with $\hat\sigma_i\ne\sigma_i$ has expectation at least $\frac14e^{-1/4}>\frac3{16}$. Thus, it is at least $\frac18$ with probability at least $\frac1{14}>\delta$. By \eqref{eq:signs}, for some $\sigma$, with probability greater than $\delta$ the excess error under $P_\sigma$ is at least
\begin{equation}\label{eq:lower3}
\frac{\tau\gamma}{16}=\frac1{64}\min\bigg\{\tau,\sqrt{\frac{\tau(\dN-1)}n}\bigg\}.
\end{equation}
Second, let $k:=1$, let $u_0:=x_1$ and $u_1:=x_2$, and let the labels be given by the $2$-neighbors $v$ and $v'$ from above. Let $\gamma:=\frac14\min\{1,\sqrt{L/(n\tau)}\}$. In this case, the probability in \eqref{eq:testing} is at least $\frac14\delta^{1/4}>\delta$. As before, for some $\sigma$, with probability greater than $\delta$ the excess error under $P_\sigma$ is at least
\begin{equation}\label{eq:lower4}
\frac{\tau\gamma}2=\frac18\min\bigg\{\tau,\sqrt{\frac{\tau L}n}\bigg\}.
\end{equation}

\emph{Conclusion.} Let $\epsilon$ be the maximum of the lower bounds in \eqref{eq:lower1}, \eqref{eq:lower2}, \eqref{eq:lower3}, and \eqref{eq:lower4}, where the last two are understood to be zero if $\tau=0$, and the third is zero if $\dN=1$. We claim that
\[
\min\{1,A\}\le64\epsilon\qquad\text{for any }A\in\bigg\{\frac{\dDS-1}n,\ \frac Ln,\ \sqrt{\frac{\tau(\dN-1)}n},\ \sqrt{\frac{\tau L}n}\bigg\}.
\]
The first two bounds follow from \eqref{eq:lower1} and \eqref{eq:lower2}. For the remaining two, write the square root as $\sqrt{\tau x}$, where $x=(\dN-1)/n$ or $x=L/n$. If $\sqrt{\tau x}\le\tau$, the bound follows from \eqref{eq:lower3} or \eqref{eq:lower4}, respectively. Otherwise, $\sqrt{\tau x}<x$, so we can use the first two bounds and $\dN\le\dDS$. Since $\dDS\le2(\dDS-1)$ and $\dN\le(\dN-1)+L$, the claimed bound follows for $\dDS\ge2$.

Now, let $\dDS=1$, which implies that $\dN=1$ as well. If $\tau<\frac12$, then by assumption, there exist points $x_1$ and $x_2$ and two hypotheses in $\cH$ that agree at $x_1$ and differ at $x_2$ (and are defined at both points). The constructions for \eqref{eq:lower2} and \eqref{eq:lower4} only use two such hypotheses. Therefore, these bounds still hold, and the bound follows as before (note that $\dN=\dDS=1\le L$).

If $\tau\ge\frac12$, then we replace $\tau$ by one in the construction for \eqref{eq:lower4}. This is possible because $\er_{P_\sigma}(\cH)\le\frac{1-\gamma}2\le\frac12\le\tau$. The point $u_0$ is then not needed, and it suffices that two hypotheses in $\cH$ differ at a point $u_1$ (and are defined there), which is always the case for $\dDS=1$. Thus, for some $\sigma$, with probability greater than $\delta$ the excess error under $P_\sigma$ is at least $\frac18\min\{1,\sqrt{L/n}\}$. This gives the desired bound, since $\min\{1,\frac Ln\}\le\min\{1,\sqrt{L/n}\}$.

\emph{Prescribing the error rate.} Suppose now that $\tau\le\frac14$. In each of the above constructions, we can increase the error rate of the best hypothesis to exactly $\tau$ by adding noise at just one point.

For \eqref{eq:lower1} and \eqref{eq:lower2}, whenever the point is $x_1$, we independently replace its label $v_1$ with probability $\tau/(1-w)\le\frac13$ by a different label, which is a fixed function of $v_1$. Then, $v_1$ remains the more likely label at $x_1$, and the smallest possible error rate is exactly $\tau$. For any $i\ge2$, the labels at $x_1$ still give no information about $v_i$ if the other letters of $v$ are known. Therefore, the above arguments for the unseen labels remain valid.

For \eqref{eq:lower3} and \eqref{eq:lower4}, we replace the label $a_0$ at $u_0$ by a fixed different label with probability
\[
\eta:=\frac{\tau(1+\gamma)}{2(1-\tau)}<\frac12.
\]
Then, the more likely label at each point does not change, and the smallest possible error rate is now
\[
(1-\tau)\eta+\tau\frac{1-\gamma}2=\tau.
\]
Since the distribution of the label at $u_0$ is the same for every $\sigma$, the relative entropy in the proof of \eqref{eq:testing} does not change either. In all four constructions, the modified point contributes a nonnegative amount to the excess error. Therefore, the same lower bounds hold, and since the new distributions still have finite support, they satisfy $\er_P(\cH)=\tau$, as required.
\end{proof}

\section*{Independent and Concurrent Works}

We obtained \cref{thm:agnostic,thm:first-order} at the end of September 2026 and have been working on this project since then. In the meantime, several related works have appeared. Zheng \cite{Zhe26} and Zou \cite{Zou26} proved the optimal agnostic bound for partial classes with two labels. Peng and Wu \cite{PW26} proved a first-order bound as in \cref{thm:first-order}, but with $\dDS$ in place of $\dN$. Li et al.\ \cite{LHJG26}, who proved a first-order bound for finite label spaces up to logarithmic factors in August 2026, reduced these factors in the second version of their paper and also proved a lower bound as in \cref{thm:lower} for $\tau\le\frac18$. Finally, there are two anonymous preprints of December 2026. The first one \cite{Ano26} contains upper bounds as in \cref{thm:agnostic,thm:first-order}. The second one \cite{Ano26b} proves the analogue of \cref{thm:agnostic} in the transductive setting. All of these works are concurrent with ours, and \cref{thm:agnostic,thm:first-order} and their proofs were obtained independently of them.

\section*{Acknowledgments}

Steve Hanneke acknowledges support by grant no.\ 2024243 from the United States--Israel Binational Science Foundation (BSF).

Shay Moran acknowledges support by ISF grant 2362/26, by the Technion Center for Machine Learning and Intelligent Systems (MLIS), and by the European Union (ERC, GENERALIZATION, 101039692). Views and opinions expressed are, however, those of the author(s) only and do not necessarily reflect those of the European Union or the European Research Council Executive Agency. Neither the European Union nor the granting authority can be held responsible for them.

\section*{AI Disclosure}

The proofs were developed in collaboration with ChatGPT 6, 6.2, and 6.3 Astra. The manuscript was subsequently written with additional assistance from Claude, ChatGPT, and Gemini. The authors take full responsibility for all content in the paper.

\phantomsection
\addcontentsline{toc}{section}{References}
\renewcommand{\bibfont}{\small}
\urlstyle{same}
\newcommand{\etalchar}[1]{$^{#1}$}

\end{document}